\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{tikz,needspace}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Hamilton cycles in vertex-transitive graphs},
  pdfauthor={Jie Ma and Ziyuan Zhao},
  pdfsubject={Hamilton paths with prescribed ends and Hamilton cycles with prescribed matching edges}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\layerprop}[1]{Lemma~\hyperlink{layer:#1}{\ref*{lem:layer}(#1)}}
\newcommand{\localhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\definecolor{ink}{RGB}{23,60,80}
\definecolor{pairred}{RGB}{172,47,34}
\definecolor{pairblue}{RGB}{15,83,155}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\cO}{\mathcal O}
\newcommand{\cX}{\mathcal X}
\newcommand{\en}{\mathcal E}
\newcommand{\avg}[2]{\left\langle #1,#2\right\rangle}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Fz}{E_0}
\newcommand{\err}{\alpha}
\begin{document}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\begin{center}
  {\Large\bfseries Hamilton cycles in vertex-transitive graphs\par}
  \vspace{1.2em}
  {\large
  Jie Ma\footnote{School of Mathematical Sciences, University of Science and
  Technology of China, Hefei, Anhui 230026, China, and Yau Mathematical
  Sciences Center, Tsinghua University, Beijing 100084, China.
  Supported by the National Key Research and Development Program of
  China (\texttt{2023YFA1010201}) and the National Natural Science Foundation
  of China (grant \texttt{12125106}).
  \href{mailto:jiema@ustc.edu.cn}{\texttt{jiema@ustc.edu.cn}}.}%
  \quad and\quad
  Ziyuan Zhao\footnote{School of Mathematical Sciences, University of Science
  and Technology of China, Hefei, Anhui 230026, China.
  Supported by the Innovation Program for Quantum Science and Technology
  (\texttt{2021ZD0302902}).
  \href{mailto:zyzhao2024@mail.ustc.edu.cn}{\texttt{zyzhao2024@mail.ustc.edu.cn}}.}\par}
\end{center}
\endgroup
\setcounter{footnote}{0}
\begin{abstract}
We prove a strengthening of Lov\'asz's conjecture for connected
vertex-transitive graphs of sufficiently large degree. Any two
distinct vertices of such a graph are joined by a Hamilton path
unless they lie in the same part of a bipartition.
\end{abstract}

\section{Introduction}

Unless stated otherwise, graphs are finite, simple and undirected. A graph is
\emph{vertex-transitive} if its automorphism group acts transitively
on its vertices. A path or cycle is \emph{Hamiltonian} if it contains
every vertex. In 1969 Lov\'asz~\cite{Lov} asked whether every connected
vertex-transitive graph has a Hamilton path. A conjecture attributed
to Thomassen (see~\cite{GLSTY}) asserts that every sufficiently large
such graph has a Hamilton cycle.

Let $\ell$ be the length of a longest cycle in a connected
vertex-transitive graph of degree $d$ on $n\ge3$ vertices.
In 1979 Babai~\cite{Babai} proved that $\ell\ge\sqrt{3n}$ by studying
intersections of longest cycles (see also~\cite{GLSTY,MZint,NSTW}).
The first improvement in the exponent came in 2023, when
DeVos~\cite{DeVos} raised it to $3/5$. Subsequent bounds include
$n^{2/3-o(1)}$~\cite{BCPS} and $n^{1-o(1)}$~\cite{BCPSdraft,LM}.
In~\cite{MZ} we proved a linear lower bound and showed that
$\ell\ge(1-d^{-1/100})n$ for large $d$ (see also~\cite{CHS}).
For fixed $d$, this estimate still allows a linear number of
vertices outside a longest cycle.

Christofides, Hladk\'y and M\'ath\'e~\cite{CHM} proved that $\ell=n$
for $d\ge\varepsilon n$ and $n$ sufficiently large in terms of
$\varepsilon>0$. Brada\v c et al.~\cite{polylog} announced that a
suitable power of $\log n$ suffices.

A Hamilton cycle gives a Hamilton path starting at any prescribed
vertex $v$. In an odd cycle, however, every Hamilton path starting
at $v$ ends at a neighbour of $v$.

In a regular bipartite graph of positive degree the two parts have
equal size, so every Hamilton path has its ends in opposite parts.
In 1981 Chen and Quimpo~\cite{CQ} proved that this is the only
restriction for connected graphs of degree at least three admitting
a transitive abelian group of automorphisms. Our first main result
gives the same conclusion for all connected vertex-transitive graphs
of sufficiently large degree.

\begin{theorem}\label{thm:ends}
There is an absolute constant $d_0$ such that every connected
vertex-transitive graph $G$ of degree at least $d_0$ has a Hamilton
cycle. Two distinct vertices of $G$ are the ends of a Hamilton path
if and only if $G$ is nonbipartite or they lie in opposite parts.
\end{theorem}

In such a graph, every edge $uv$ lies on a Hamilton cycle obtained
by adding $uv$ to a Hamilton path from $u$ to $v$. Our second main
result allows us to prescribe the intersection of a Hamilton cycle
with a \emph{matching}, a set of pairwise disjoint edges. Write
$E(J)$ for the edge set of a graph $J$.

\begin{theorem}\label{thm:matching}
There are absolute constants $c>0$ and $d_0$ such that for every
connected vertex-transitive graph $G$ of degree $d\ge d_0$, every
matching $M$ in $G$ with $|M|\le cd$ and every $M'\subseteq M$,
there is a Hamilton cycle $C$ in $G$ with
\[
                         E(C)\cap M=M'.
\]
\end{theorem}

After obtaining our main results, we learned of Buci\'c's proof
in Lean~\cite{Buc} that every connected vertex-transitive graph of
sufficiently large degree has a Hamilton cycle.

\Needspace{10\baselineskip}
\section{A common extension to linear forests}\label{sec:common}

Theorems~\ref{thm:ends} and~\ref{thm:matching} follow from a single
result. To obtain a Hamilton path from $u$ to $v$, we may add $uv$
if necessary and seek a Hamilton cycle through $uv$. To prescribe
the intersection with a matching, we shall specify all the edges of
the cycle among the ends of the matching.

For a graph $J$, let $V(J)$ denote its vertex set and $d_J(v)$ the
degree of $v$. For $S\subseteq V(J)$,
write $J[S]$ for the subgraph induced by $S$ and
$J-S=J[V(J)\setminus S]$. A \emph{linear forest} is a disjoint union
of paths, possibly including isolated vertices. If $C$ is a cycle
and $S$ is a proper subset of $V(C)$, then $C[S]$ is a linear forest.

Let $G$ be a graph, let $X,S$ be disjoint subsets of $V(G)$ and let
$P$ be a linear forest on $S$. Write $(G-X)+P$ for the graph obtained from $G-X$
by adding all edges of $P$ missing from $G$. We seek a Hamilton
cycle $C$ in $(G-X)+P$ such that $C[S]=P$.

Suppose that $G$ is bipartite with parts $V^+,V^-$. Put $d_P(v)=0$
for $v\notin S$. Of the two edges of $C$ at a vertex $v\notin X$,
exactly $2-d_P(v)$ belong to $E(C)\setminus E(P)$. All these edges
join the two parts, so counting them from either side gives
\begin{equation}\label{eq:balance}
  \sum_{v\in V^+\setminus X}(2-d_P(v))
    =\sum_{v\in V^-\setminus X}(2-d_P(v)).
\end{equation}
We call $(X,S,P)$ \emph{balanced} if $G$ is nonbipartite or
\eqref{eq:balance} holds.

\begin{theorem}\label{thm:main}
There exist absolute constants $\gamma>0$ and $d_0$ with the following
property. Let $G$ be a connected vertex-transitive graph of degree
$d\ge d_0$. For every balanced triple $(X,S,P)$ as above with
$|X|+|S|\le\gamma d$, the graph $(G-X)+P$ has a Hamilton cycle $C$
such that $C[S]=P$.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:ends} and~\ref{thm:matching}]
Increase $d_0$ if necessary so that $d_0\ge3$ and $\gamma d_0\ge2$.
Take $X=S=\varnothing$ in Theorem~\ref{thm:main} to obtain a Hamilton
cycle. Now take $X=\varnothing$, $S=\{u,v\}$ and $P$ the single
edge $uv$. If $G$ is bipartite, its parts have equal size by
regularity, so a Hamilton path must have ends in opposite parts.
For every allowed pair the triple is balanced. Deleting $uv$ from
the resulting cycle gives the required path.

For Theorem~\ref{thm:matching}, take $c=\gamma/2$ and $X=\varnothing$.
Let $S$ be the set of ends of the edges in $M$, so that
$|S|=2|M|\le\gamma d$. Let $P$ be the graph on $S$ with edge set
$M'$, leaving the ends of the edges in $M\setminus M'$ isolated.
If $G$ is bipartite, each edge of $M'$ reduces both sides
of~\eqref{eq:balance} by one. Thus the triple is balanced. Since
$P$ is a subgraph of $G$, Theorem~\ref{thm:main} gives a Hamilton
cycle $C$ in $G$ with $C[S]=P$, and hence $E(C)\cap M=M'$.
\end{proof}

If $G$ is nonbipartite, taking $S=\varnothing$ in
Theorem~\ref{thm:main} shows that $G$ remains Hamiltonian after
deleting any set of at most $\gamma d$ vertices. This is best possible
up to the constant, since deleting all $d$ neighbours of a vertex
isolates it.

\Needspace{8\baselineskip}
\localhead{Outline of the proof}
Our proof of the linear bound in~\cite{MZ} combined a structure
theorem of DeVos and Mohar~\cite{DM} with an argument of Segal and
Verstra\"ete~\cite{SV} for long cycles in tough graphs. In the present
paper we use an idea from the proof of Chv\'atal's conjecture on
tough graphs.

For $t>0$, a graph is called \emph{$t$-tough} if deleting any $s$
vertices leaves at most $s/t$ components whenever it leaves more
than one. Chv\'atal~\cite{Chv} conjectured, and Chen, Folz and
Shan~\cite{CFS} proved, that for some $t>0$ every $t$-tough graph
on at least three vertices has a Hamilton cycle. Large degree alone
does not guarantee high toughness even for vertex-transitive graphs.
For example, deleting one part of the complete bipartite graph
$K_{d,d}$ leaves $d$ isolated vertices.

We use the \emph{switches} of Chen, Folz and Shan. A switch gives
two ways of pairing four vertices by disjoint paths, both using
the same set of vertices. If the two paths in one pairing lie on
different cycles, changing the pairing joins the cycles. Suppose
that the paths between successive switches connect all the switches.
Then we can join all the cycles that pass through switches into
one cycle. A cycle missing the switches survives every change of
pairing.

We first cut a family of disjoint cycles into paths and attach
both ends of each path to switches. After
connecting the switches, we cover the remaining vertices by a second
family of cycles. These cycles also contain the prescribed edges.
We wish to insert the second family into the paths without changing
the set of ends.

For example, let $ab$ be an edge of a path and $xy$ an edge of a
cycle disjoint from the path. If $ax$ and $by$ are edges, replacing
$ab,xy$ by $ax,by$ gives a path on the union with the same ends.
This exchange requires a $4$-cycle. Since $G$ may have large girth,
we exchange the two perfect matchings of longer even cycles, which
we call \emph{gates}. We choose the gates so that every cycle of
the second family is cut at least once and every path of the first
family at most once. A path cut once leaves two pieces, each with
an end attached to a switch. A second cut would leave a middle
piece with neither end attached.

We describe the exchange in Section~\ref{sec:join}. To have enough
choices of cuts we need long cycles in both families. We construct
them by the same argument in Section~\ref{sec:long}. The matchings
used to form the second family must cover the vertices left over
when we connect the switches. By the partition lemma in
Section~\ref{sec:layer}, we can fix sparse graphs in which to find
these matchings before we know which vertices will be left over.

In Sections~\ref{sec:pieces}--\ref{sec:finish} we deduce
Theorem~\ref{thm:main} from the partition lemma. We prove the lemma
in Sections~\ref{sec:tests}--\ref{sec:short} and return to prescribed
ends after vertex deletions in Section~\ref{sec:last}.

\Needspace{9\baselineskip}
\section{Joining two families of cycles}\label{sec:join}

\localhead{Notation}
Write $e(J)=|E(J)|$ and $e_J(Y)=e(J[Y])$ for $Y\subseteq V(J)$.
Let $N_J(Y)$ be the union of the neighbourhoods of the vertices in
$Y$, which may meet $Y$. For disjoint $Y,Z\subseteq V(J)$,
let $e_J(Y,Z)$ count edges between them. Write $\Delta(J)$ for the
maximum degree and $\dist_J(x,y)$ for the length of a shortest
$x,y$-path, with value $\infty$ if there is none. Length counts
edges, and a path may have length zero. A cut divides the vertex
set into two sides, either of which may be empty. Its size is the
number of edges between the sides. Disjointness of paths, cycles and
other subgraphs always means vertex-disjointness unless specified otherwise.

For a positive integer $m$, write $[m]=\{1,\ldots,m\}$. Logarithms
are natural unless a base is indicated. We write $a=(1\pm b)c$ for
$|a-c|\le b|c|$ when $b\ge0$. Subscripts on $O$ indicate permitted
dependence of the implicit constant. A \emph{bit} is an element of
$\{0,1\}$. We use $\Pr$ and $\E$ for probability and expectation.

\localhead{Switches}
A \emph{switch} consists of four distinct vertices called
\emph{terminals} and two \emph{states}. Each state is a pair of
disjoint paths with these four ends. The two states cover the same
vertices and pair the terminals differently. We identify the switch
with the union of its two states.

For paths joining pairs of terminals, form a multigraph with one
vertex per switch and one edge per path, joining the switches of
its two ends. Loops are allowed. We say that the paths \emph{connect
the switches} if this multigraph is connected.

\Needspace{6\baselineskip}
\begin{lemma}[{\cite[Lemma 2.8]{CFS}}]\label{lem:merge}
Let disjoint paths pair the terminals of a nonempty family of
disjoint switches and connect the switches. If the path interiors
are nonempty and partition the vertices outside the switches,
some choice of states gives a Hamilton cycle containing all the paths.
\end{lemma}

\begin{proof}
Every choice gives a spanning union of disjoint cycles. Minimize
their number. If there is more than one, connectivity gives a switch
whose two paths lie on different cycles. Changing its state joins
them, a contradiction.
\end{proof}

\localhead{Joining the two families}
We shall first use three terminals of each switch to connect all the
switches. To apply Lemma~\ref{lem:merge}, we still need paths pairing
the fourth terminals and covering all remaining vertices.

Let $A$ be a family of disjoint nontrivial paths, whose ends we call
\emph{roots}. Let $B$ be a family of disjoint cycles avoiding $A$.
We want to cover the same vertices by paths with precisely the
roots as ends. For this we use disjoint even cycles called \emph{gates}.
On each gate designate one perfect matching as the \emph{default
matching}. Its edges, called \emph{pairs}, must belong to paths of
$A$ or cycles of $B$, and are called $A$-pairs or $B$-pairs accordingly.
No two $B$-pairs may be consecutive in the cyclic order of the pairs
on a gate. To \emph{open} a gate is to replace its default matching by
the other perfect matching. Selecting a gate selects all its pairs.
See Figure~\ref{fig:gate}.

\begin{lemma}\label{lem:gate}
Select gates so that each cycle in $B$ contains at least one
selected pair and each path in $A$ contains at most one. Opening
these gates gives disjoint paths on the same vertices with precisely
the roots as ends.
\end{lemma}

\begin{proof}
Delete the default matchings of the selected gates. Each remaining
piece of a cycle in $B$ is a path. Each cut in $A$ gives two paths with
one root each. By the condition on consecutive pairs, both ends of
every piece of $B$ are now joined to ends of pieces of $A$.
The remaining new edges join pieces of $A$ directly. Each piece
of a cut path has just one end to rejoin, even when the piece is a
single root. Hence each resulting path has two roots.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
\foreach \shift/\state in {0/0,7.0/1}{
 \begin{scope}[xshift=\shift cm]
 \foreach \i/\a in {0/112.5,1/67.5,2/22.5,3/-22.5,4/-67.5,5/-112.5,6/-157.5,7/157.5}{
   \coordinate (v\i) at ({1.48*cos(\a)},{1.08*sin(\a)});
 }
 \foreach \i/\j in {0/1,2/3,4/5,6/7}{
   \ifnum\state=0
     \draw[ink,line width=1.35pt] (v\i)--(v\j);
   \else
     \draw[black!40,densely dashed] (v\i)--(v\j);
   \fi
 }
 \foreach \i/\j in {1/2,3/4,5/6,7/0}{
   \ifnum\state=0
     \draw[black!40,densely dashed] (v\i)--(v\j);
   \else
     \draw[ink,line width=1.35pt] (v\i)--(v\j);
   \fi
 }
 \foreach \i/\j/\s in {0/1/1,5/4/-1}
   \draw[pairblue,line width=1.05pt] (v\i) .. controls +(-.9,\s) and +(.9,\s) .. (v\j);
 \foreach \i/\s/\t in {2/1/1,3/1/-1,6/-1/-1,7/-1/1}{
  \draw[pairred,line width=1.05pt] (v\i)--({2.38*\s},{.84*\t})
       node[fill=pairred,inner sep=1.8pt]{};
 }
 \foreach \i in {0,...,7} \fill[ink] (v\i) circle (1.8pt);
 \ifnum\state=0
   \node at (0,.70) {$B$};
   \node at (0,-.70) {$B$};
   \node at (1.06,0) {$A$};
   \node at (-1.06,0) {$A$};
   \node at (0,-2.10) {Default matching};
 \else
   \node at (0,-2.10) {After opening the gate};
 \fi
 \end{scope}
}
\draw[-{Stealth},ink,line width=.8pt] (2.75,0)--(4.25,0);
\end{tikzpicture}
\caption{One gate opens two cycles. The squares are roots. The curved
arcs stand for the rest of the two cycles, and dashed edges are unused.
The two paths on the right each have two roots.}
\label{fig:gate}
\end{figure}

\Needspace{13\baselineskip}
\localhead{Two selection tools}
A \emph{conflict} is an unordered pair of distinct objects.
When bounding the number of objects conflicting with a given one,
we include the object itself. In the next lemma let $\Delta$ be an
upper bound on this number, for edges or for list entries as appropriate.

\begin{lemma}\label{lem:conflict}
A nonempty loopless multigraph has a spanning tree without conflicts
if every partition into $p\ge2$ nonempty parts has more than
$2\Delta(p-1)$ edges between parts.

In particular, from lists of size greater than $2\Delta$ we can choose
one entry per list without conflicts.
\end{lemma}

\begin{proof}
The partition condition implies connectivity. Given $h$ conflicts, delete the edges in the
conflicts and all edges conflicting with them. At most $2\Delta h$
edges are deleted. If $p\ge2$ components remain, the hypothesis on
the partition into these components gives $p-1<h$. Thus the number
of components increases by at most $h$, as required by
\cite[Lemma 3.6]{CFS}. For the second assertion, take a star with
a leaf for each list and an edge to the centre for each option of
that list. Every part missing the centre contributes a whole list of
crossing edges.
\end{proof}

We shall also use the Lov\'asz local lemma. Consider finitely many
bad events in a product of independent random variables. For each such
event $E$, let $D_E$ be a set of variables determining it, and assign
$E$ weight $0\le x_E<1$. If the sum of the weights of events using
any one variable is at most $\lambda<1$ and
\begin{equation}\label{eq:lll}
                 \Pr(E)\le x_E(1-\lambda)^{|D_E|}
\end{equation}
for every $E$, all the events can be avoided. Indeed, for each $E$
assign each other event $E'$ sharing a variable with $E$ to one such
variable. In each group the product of $1-x_{E'}$ is at least
$1-\lambda$, so the asymmetric local lemma~\cite[Lemma 5.1.1]{AS} applies.

\section{Making the cycles long}\label{sec:long}

We shall obtain the paths of $A$ by cutting long cycles.
Until we cut them, $A$ denotes this family of cycles. We need many
choices of where to cut in $A$ and which gates to open in $B$.
We control short returns in both families by the same argument (cf.~\cite{Buc}).

For a large real parameter $g$ put
\begin{equation}\label{eq:scale}
   a=\lceil\log_2 g\rceil,\qquad j=a^3,\qquad k=\lceil g^{10}\rceil .
\end{equation}

\localhead{Links and matchings}
Start with disjoint even cycles of length at most $Cg$, for a fixed
constant $C$. Some are gates, with their pairs already classified
as $A$-pairs or $B$-pairs. The others are called \emph{ordinary cycles}
and each is assigned to one of the two families. We call all these
cycles \emph{short cycles}.

In $A$ take the vertices of its ordinary cycles and the ends of
all $A$-pairs. In $B$ take only the vertices of its ordinary cycles.
In either case these vertices are paired by disjoint paths, called
\emph{links}, whose interiors avoid the set. In our application the
$B$-pairs lie inside the links of $B$.

For the rest of this section represent each link by one edge,
distinguishing it from any other edge with the same ends. Write
$D$ for this perfect matching. A bit for each ordinary cycle chooses one of its
two perfect matchings. For a vector $\omega$ of these bits, denote
the union of the chosen matchings by $F_\omega$, including also all
$A$-pairs when working in $A$. Thus $D$ and $F_\omega$ are perfect
matchings on the same set. Their union, counting edges with multiplicity,
is a collection of alternating cycles.

Identify a perfect matching with the map taking each vertex to its
partner. A \emph{step} from $x$ traverses a link and then a matching
edge, ending at
\[
                         Q_\omega x=F_\omega D x .
\]
The short cycle containing $Dx$ is the \emph{name} of the step. A
step with an ordinary name queries the bit of that cycle. A step with
a gate as its name is said to \emph{meet} that gate. It uses an
$A$-pair and queries no bit.
Each alternating cycle gives two orbits of the permutation $Q_\omega$,
one for each direction. Its length in steps is the number of links
it contains. A sequence of consecutive steps may go round the cycle
more than once.

\localhead{The short walk condition}
Allow all links, all edges of the ordinary cycles of the family and,
in $A$, the $A$-pairs. The walk need not respect any one choice of
$\omega$. We require that for $1\le m\le4j$, no walk using exactly
$m$ links, all distinct, and at most $m+2$ other edges has
\begin{enumerate}
\item[(i)] equal ends,
\item[(ii)] both ends on the same short cycle if $m\ge a$, or
\item[(iii)] both ends on the same gate in $A$.
\end{enumerate}

Fix an integer $L_0\ge1$. In $B$ every step queries a bit, so we may take $L_0=1$.

\begin{lemma}\label{lem:long}
Assume the short walk condition and that any $L_0$ consecutive
steps query a bit for every $\omega$. For $g$ sufficiently large
in terms of $C,L_0$, some $\omega$ makes all cycles longer than
$k^2$ steps and, in $A$, ensures that any $k$ consecutive steps
meet each gate at most once.
\end{lemma}

\begin{proof}
A \emph{trajectory} of $m$ steps is a sequence $x_0,\ldots,x_m$
with $x_{i+1}=Q_\omega x_i$ for $0\le i<m$ and some fixed $\omega$.
We first show that a trajectory of at most $2j$ steps is determined
by its ordered ends, even if its length and $\omega$ are unknown.
It repeats no vertex, including the intermediate vertices $Dx$.
Otherwise a shortest closed portion uses distinct links and at most
one more matching edge than links, contrary to (i). An immediate
reversal of a link is excluded by alternation.

Now suppose two such trajectories with
the same ends diverge. Neither is an initial segment of the other.
Their first different edges are matching edges. Beyond the divergence
choose a common vertex minimizing the sum of its two positions.
The two portions up to that vertex are internally disjoint and their
union is a cycle with at least one link. They use at most $4j$ links
and at most two more matching edges. This contradicts (i).

Now consider a trajectory $x_0,\ldots,x_{m+1}$ with $1\le m\le2j$
whose first and last steps have the same name.
From $x_1=F_\omega Dx_0$ follow the trajectory to $Dx_m$.
This portion lies in the last $m$ steps, so it uses $m$ distinct
links and $m-1$ matching edges. Its ends lie on the named cycle. Thus (ii) gives $m<a$ and (iii) excludes a
gate even at these shorter distances.

\localhead{The bad events}
Choose the bits independently and uniformly. For a possible trajectory
$x_0,\ldots,x_m$, let $b_i$ denote the short cycle containing $Dx_i$,
also for $i=m$. For each $a\le m\le k^2$ forbid the event that this
trajectory occurs if
\[
  b_0=b_m,\qquad b_s\ne b_t\quad
       (0\le s<t<m,\ t-s\ge a).
\]
This event depends only on the ordinary bits among
$b_0,\ldots,b_{m-1}$. The name $b_m$ is known as soon as $x_m$
is known. Extending the trajectory by one step, the preceding
paragraph gives $m>2j$.

\localhead{The probability at a given bit}
Fix an ordinary bit, a position $0\le i<m$ where it is queried, the vertex
$x_i$ and $m$. For these data distinct trajectory events are disjoint,
since $Q_\omega$ is a permutation. We bound their total probability.
If $i\le m-j$, expose the trajectory from $x_i$ in both directions
up to $x_0$ and $x_{m-j}$. Otherwise expose it up to $x_j$ and $x_m$.
A backwards step uses $Q_\omega^{-1}=DF_\omega$ and queries exactly
the bit of the corresponding forward step, if any. In either case
the unexposed portion has $j$ steps, with one end known. Since
$b_0=b_m$, the unknown end $x$ must have $Dx$ on a specified short
cycle. This leaves at most $Cg$ choices for $x$, since $D$ is a
bijection. By uniqueness each determines at most one missing portion.

In a possible completion at least $\lfloor j/L_0\rfloor$ steps of the
missing portion query ordinary bits. Any one name occurs at most $a$
times among the first $m$ steps. At most $a$ names in the missing
portion have already been queried, since such a name must occur within
$a$ positions of the boundary. Each new ordinary name specifies the
value of its bit, as the two matchings have different partners at
each vertex. Conditional on any exposed history the unqueried bits
are still independent and fair. Thus the total probability for our
fixed data is at most
\[
                       Cg\,2^{\,a-\lfloor j/L_0\rfloor/a}.
\]
This is smaller than any fixed negative power of $g$ for sufficiently
large $g$, since $j=a^3$. For each bit there are at most $Cg$
choices of $x_i$ and thus $O(gk^4)$ choices of $x_i,i,m$.
Consequently the sum of twice the probabilities of all events using
a given bit is at most $1/(2k^2)$. Each event uses at most $k^2$ bits.
As $(1-1/(2k^2))^{k^2}\ge1/2$, \eqref{eq:lll} applies with twice
the probabilities as weights.

A repeated name at distance in $[a,k^2]$ would give a forbidden
trajectory by choosing a shortest such interval. A cycle of at most
$k^2$ steps gives such a repetition, going round more than once if
its length is less than $a$. For gates, (iii) excludes the remaining
distances less than $a$.
\end{proof}

\section{The partition lemma}\label{sec:layer}

We first reduce the prescribed forest to a matching. We then state
the partition lemma for the resulting instance. Its main feature is
that the partition and a bounded number of sparse graphs can be fixed
before we know which vertices the construction will leave unused.

\subsection{Reduction to a matching}\label{sub:reduce}

We work throughout with an instance $G,X,S,P,d$ of
Theorem~\ref{thm:main}, with $\gamma<1/4$.
Move the internal vertices of the nontrivial paths of $P$ from $S$ to
$X$ and replace each such path by the edge joining its ends. Isolated
vertices stay in $S$. Denote the new sets by $X_0,S_0$ and the resulting
matching by $M_0$. Each moved vertex contributed zero to
\eqref{eq:balance}, and the degrees at all other vertices are unchanged.
Given a Hamilton cycle in $(G-X_0)+M_0$ inducing $M_0$ on $S_0$,
replace each matching edge by its original path. Every other edge at a vertex
of $S_0$ goes outside $S$, so the expanded cycle induces exactly $P$.

If $G$ is nonbipartite and $|V(G)\setminus X_0|$ is odd, we make one
further change. Add to $M_0$ a \emph{distinguished edge} of $G$ with
both ends outside $X_0\cup S_0$, and add its ends to $S_0$. Such an
edge exists since $|X_0|+|S_0|<d$. It may be left on the final cycle.
This extra edge will be used to balance the two sides in
Section~\ref{sec:groups}. We continue to write $X_0,S_0,M_0$ for the
resulting sets and matching, with $|X_0|+|S_0|\le 2\gamma d$ for
$d\ge 2/\gamma$.

\subsection{Lifts and layers}

If $G$ is bipartite, put $H=G$ and call each vertex its own lift.
Otherwise take the bipartite double cover $H$ of $G$. Here each vertex $v$
has lifts $v^+,v^-$ and each edge $vw$ gives edges $v^+w^-,w^+v^-$.
The map from a lift to its original vertex is the \emph{projection}.
Since $G$ contains an odd cycle, any two vertices of $G$ are joined
by walks of both parities, so $H$ is connected. Automorphisms of $G$
lift to $H$, and interchanging the two sides is also an automorphism.
Thus $H$ is vertex-transitive.
In both cases $H$ is $d$-regular. Write $V^+,V^-$ for its two sides
and put $\sigma_v=1$ on $V^+$ and $\sigma_v=-1$ on $V^-$.

We seek a choice of one lift of each vertex outside $X_0$ and none
of any vertex in $X_0$. Identify each retained lift with its original
vertex. We shall partition the retained lifts into a \emph{frozen set}
containing $S_0$ and a family of classes, each class on one side.
The frozen set must satisfy
\begin{equation}\label{eq:frozen}
              \sum_{v\ \mathrm{frozen}}\sigma_v(2-d_{M_0}(v))=0,
\end{equation}
where $d_{M_0}(v)=0$ at an unmatched vertex. Only the edges of $M_0$
may be used without regard to the sides of their ends.

Prescribe for each class a positive rational number, its \emph{width}.
The widths on each side sum to $p_0$, where $p_0=1$ if $H=G$ and
$p_0=1/2$ otherwise. Class sizes are required to be proportional to
their widths, with the same factor on both sides, of order $|V(G)|$.

A \emph{layer} $U$ of width $p$ is a union of classes of total width
$p$ on each side. Put $U^\pm=U\cap V^\pm$. Layers may overlap.
For example, if $U,W$ have the same width, then $U^+\cup W^-$ is
also a layer of this width. In particular a layer is specified by its
classes before its vertices have been chosen.

For $0<\eps<1/2$ put
\begin{equation}\label{eq:M}
 m_*=\min\{|Y|:\ \varnothing\ne Y\subseteq V(G),\ e(G[Y])\ge
                    \eps d|Y|\},\qquad g=\tfrac1{25}\log m_* .
\end{equation}
The full vertex set qualifies and $m_*\ge 2\eps d+1$. In particular,
$g$ can be made arbitrarily large after $\eps$ has been fixed.

\subsection{The properties of the partition}\label{sub:requests}

For positive integers $t,q_0$ and a constant $\beta>0$, put
\[
             T=t^{32},\qquad D_0=\lceil1000q_0/\eps\rceil .
\]
A \emph{request} specifies one of (a)--(e) below and the layers
involved, given by their classes. The graphs in (a)--(c), called
\emph{supports}, and the candidate graphs in (e) are subgraphs of $H$
fixed with the partition. In (d) and (e) we must then be able to
choose matchings in response to further data. We include the supports
needed for (d) among the requests.

\localhead{\hypertarget{layer:a}{(a) Within a layer}}
On a layer $U$ we require a connected support of maximum degree at most
$2t$ with a perfect matching. Every cut of this support with at least
$64$ vertices on each side must have at least $32t$ edges.

\localhead{\hypertarget{layer:b}{(b) Between layers}}
Let $B,U$ be disjoint layers of widths $b,p$ with $b\le p$.
The request may add all frozen vertices to $B$ without changing $b$.
We require a support between the resulting set and $U$ of maximum
degree at most $2t$. If $p=60b$, every $s$ vertices of the resulting
set must have at least $50s$ neighbours in $U$.

\localhead{\hypertarget{layer:c}{(c) Packing short cycles and switches}}
On a layer $U$ we require a support $\Gamma$ of maximum degree at most
$2D_0$. For every $R\subseteq U$, if $\Gamma[R]$ has no nonempty
subgraph of order at most $m_*$ and minimum degree at least $q_0$, then
\[
                  |S|\le2|N_\Gamma(S)\setminus S|\qquad(S\subseteq R).
\]
We call $\Gamma$ a \emph{packing graph}. The \emph{width} $p_J$ of
a support $J$ in (a) or (c) is the width of its layer. In (b) put
$p_J=p$, even if we included the frozen vertices.

\localhead{\hypertarget{layer:d}{(d) Adding vertices to a matching}}
Let $B,U$ be as in (b), with $B$ enlarged if requested. Form a set $E$ by taking zero, one or two copies of
each vertex of $B$. On $U$ use the support in (a). Each copy
inherits the side of its original vertex and is joined only to its
neighbours in $U$ in the support in (b). We require this graph on
$U\cup E$ to have a perfect matching for every choice of $E$ meeting
the following conditions.

There are equally many copies of frozen vertices on the two sides. The other
copies can be paired across the sides, with a walk between the
original vertices of each pair using supports disjoint from $U$.
Count every step against one such support containing its edge.
Let $m_J$ be the maximum, over edges of $J$, of the number of steps
along the edge charged to $J$ in all these walks. We require
\begin{equation}\label{eq:budget}
                         b+\sum_J m_J p_J\le\beta p .
\end{equation}
We take $m_J=0$ for an unused support. The walks only certify the
existence of the matching. They may overlap, and the matching need
not respect the pairing. In particular, we may use edges already
committed to other paths in these walks.

\localhead{\hypertarget{layer:e}{(e) Avoiding short walks}}
Consider a collection of layers with each vertex in at most two of them.
On each layer we require a \emph{candidate graph} of maximum degree
at most $2T$ with the following property.
After these graphs have been fixed, we may specify an arbitrary
graph of \emph{fixed edges} on $V(H)$ of maximum degree at most ten.
Its edges need not belong to $H$. For each integer
$10^5-1\le r\le\sqrt g$ we may also specify a symmetric relation
$\mathcal R_r$ on $V(H)$, with at most $2^r$ partners per vertex,
possibly including itself.

It must then be possible to choose a perfect matching in each candidate
graph so that, for every such $r$, no walk with ends related by
$\mathcal R_r$ uses
exactly $r$ distinct matching edges once each, at most $2r$ fixed
edges and no other edges. Matching edges are labelled by their layers
and distinguished from fixed edges. Repeated fixed edges are counted
with multiplicity.

\begin{lemma}[Partition lemma]\label{lem:layer}
Choose $t$ sufficiently large, then $0<\eps\le T^{-4}$, then
$q_0$ sufficiently large in terms of $t,\eps$. There is a $\beta>0$
such that for any fixed class widths and finite list of requests
the following holds. For sufficiently small $\gamma>0$ and sufficiently
large $d$, we can choose lifts and a partition satisfying
\eqref{eq:frozen} and all the requests.
\end{lemma}

Two features of the order of choice will be useful. First, $\beta$ is
independent of the widths and of the number of requests. Secondly, we
can request (e) separately for two collections. The fixed edges in
the second request may then depend on the matchings chosen in the
first. We prove Lemma~\ref{lem:layer} in
Sections~\ref{sec:tests}--\ref{sec:short}.

\subsection{Pairing the extra vertices}

The following observation supplies the walks for \layerprop{d}. An
edge of the multigraph may itself represent a walk. Its ends must
be on opposite sides, and each use of the edge counts all the steps
of the walk.

\begin{lemma}\label{lem:cancel}
Let $R,B$ be multigraphs on the same bipartition, with
$a_v=d_R(v)-d_B(v)\in\{0,1,2\}$ for each vertex $v$. One can pair
$a_v$ copies of each $v$ across the bipartition by edge-disjoint trails
in the multigraph union of $R$ and $B$. The pairs split into two
matchings on the original vertices.
\end{lemma}

\begin{proof}
Call the edges of $R$ red and those of $B$ blue. At every vertex
match each incident blue edge to a different incident red edge.
Following these local matchings from the unmatched red ends gives
alternating trails starting and ending with red. Closed components
with no unmatched end can be discarded. Each trail has odd length,
so its ends are on opposite sides. Replace it by an edge. The resulting
bipartite multigraph has maximum degree two. Colour its paths and even
cycles alternately to get the two matchings.
\end{proof}

\section{Short cycles and switches}\label{sec:pieces}

We now prepare the short cycles used in Section~\ref{sec:long} and
the switches used in Section~\ref{sec:join}. For the gates we need
a little more. A short walk along possible links of $A$ should be able
to reach only a few vertices of any one gate. The following lemma
allows us to impose this condition before choosing the links.

\begin{lemma}\label{lem:ball}
Let $D$ be sufficiently large, and let $B$ be a nonempty bipartite graph
on $m$ vertices of minimum degree at least $2D$. If $B\subseteq J$ and
$\Delta(J)+1\le D^{10}$, then $B$ has a cycle $C$ of length $O(\log m)$
such that for all $v\in V(J)$ and integers $s\ge0$,
\begin{equation}\label{eq:ball}
       |\{w\in V(C):\dist_J(v,w)\le s\}|\le500(1+s).
\end{equation}
\end{lemma}

\begin{proof}
Grow a rooted tree in $B$ level by level. Keep a new vertex only if
any two vertices on its path to the root have tree distance at most
$100$ times their distance in $J$ plus $100$. Looking at the first and
last visits to a ball of radius $s$, we see that each such path has
at most $101+200s$ vertices in the ball.

Before imposing the restriction on a new level, try all extensions
from the current level other than steps back to a parent. If one meets
the old tree, or two reach the same new vertex, we have a cycle in the
union of two old root paths and at most one new vertex. This gives
\eqref{eq:ball}. Otherwise all extensions have distinct new ends.
If the new end fails the restriction at an ancestor $\ell$ edges back,
then $\ell>100$ and its distance in $J$ from that ancestor is less
than $\ell/100$. At most $D^{\ell/10}$ ends can fail at that ancestor
for this $\ell$.

Let $n_i$ be the size of level $i$. Until we find a cycle,
\[
 n_{i+1}\ge(2D-1)n_i-
       \sum_{\ell=101}^{i+1}D^{\ell/10}n_{i+1-\ell}\ge Dn_i.
\]
Indeed, assuming the second inequality at all earlier levels,
the sum divided by $n_i$ is at most
$\sum_{\ell\ge101}D^{1-9\ell/10}<1$. Thus we find a cycle within
$O(\log m)$ levels. Its length is $O(\log m)$, and it is even.
\end{proof}

\localhead{Reaching a switch}
An \emph{access} from a vertex $v$ to a switch is a path from $v$
to a terminal meeting the switch only at that terminal. It may have
length zero. We use the following result in a slightly weaker form.

\begin{lemma}[{\cite[Lemma 6.1]{CFS}}]\label{lem:switch}
In a graph of order $m$ and minimum degree at least $10^{10}$, from any
given vertex there is an access to a switch such that their union
has $O(\log^3(8m))$ vertices.
\end{lemma}

We shall need to enter a small set at a vertex determined only after
the set is chosen. A \emph{packet} consists of two disjoint switches
and a path joining a terminal of each, with interior outside both.
From every vertex of a packet there is an access within it to one of
its switches. This is immediate on the joining path. From a vertex
of one switch we can reach its terminal on the joining path and then
continue to the other switch. Indeed, the union of the two states
of a switch is connected, since the two pairings together connect the
four terminals. We use only the switch reached at the end of the access.

\begin{lemma}\label{lem:packet}
Let $q_0,D_0,m_*,g$ be as in Lemma~\ref{lem:layer} and~\eqref{eq:M}.
Any nonempty graph of order at most $m_*$ with degrees between $q_0$ and
$2D_0$ contains a packet on at most $B_*=\lceil C_*g^4\rceil$ vertices,
where $C_*$ depends only on the fixed parameters.
\end{lemma}

\begin{proof}
Colour the vertices independently and uniformly with two colours.
With positive probability every vertex has at least $q_0/4$ neighbours
of each colour. Indeed, by the binomial tail bound a failure at one
vertex has probability at most $2\exp(-q_0/16)$, and each such event
shares a variable with at most $4D_0^2$ others. Apply the local lemma,
using $D_0=O_\eps(q_0)$. Take an edge with different colours at its ends
and apply Lemma~\ref{lem:switch} in each colour class at the corresponding
end. The accesses together with the edge join the two switches.
The asserted bound follows from $\log m_*=25g$.
\end{proof}

\subsection{Reaching disjoint sets}

A \emph{packing} is a collection of disjoint subgraphs. Given a
packing of cycles or packets in $\Gamma$, write $R$ for the uncovered
vertices. Partition the covered vertices into \emph{blocks} of size
at most a positive integer $b_0$. A list is a subset of $V(\Gamma)$.
Identical lists may occur with different indices.

\begin{lemma}\label{lem:lists}
Suppose $|S|\le2|N_\Gamma(S)\setminus S|$ for all $S\subseteq R$.
If any $s$ lists together have at least $3b_0s$ distinct entries
for every $s\ge1$, there are disjoint paths in $\Gamma$, one from
an entry of each list to a different block, with all vertices before
the last in $R$.
\end{lemma}

\begin{proof}
Represent a covered vertex by its block and a vertex of $R$ by itself.
On the left of a bipartite graph put the lists and the vertices of $R$,
and on the right put the blocks and the vertices of $R$. Each list is
joined to the representatives of its entries. A left vertex of $R$ is
joined to its copy and the representatives of all its neighbours.

Take $s$ lists and $S\subseteq R$ on the left, and let $u$ be the
number of their neighbours outside the right copy of $S$.
Then $|S|\le 2b_0u$ and $3b_0s\le|S|+b_0u$, so $s\le u$.
Hall's theorem~\cite{Hall} gives a matching covering the left side. Starting at
each list, follow the matching and pass from each right vertex of $R$
to its left copy. Each vertex can be entered at most once, so the walks
from the lists are disjoint and end in distinct blocks. Choose a witnessing
vertex for the last edge into each block.
\end{proof}

\localhead{Attaching vertices to cycles}
Suppose the uncovered set $R$ satisfies the expansion condition
in Lemma~\ref{lem:lists} and the packing consists of ordinary cycles
or of gates. Take individual vertices as blocks in the first case
and default pairs in the second. Two blocks are \emph{consecutive}
if they follow one another on the same cycle in either direction.

Let the starting vertices be any subset of a disjoint layer whose width
is one sixtieth of that of the cycle layer. We can join them by disjoint
paths to distinct, pairwise nonconsecutive blocks. Each path consists
of one edge of the support in \layerprop{b} followed by a
path as in Lemma~\ref{lem:lists}. Indeed, give each starting vertex
seven copies of its list of neighbours. Any $s$ lists involve at least
$s/7$ starting vertices, so their union has size at least
$50s/7\ge 3\cdot2s$. Lemma~\ref{lem:lists} gives seven choices per
vertex, all ending in distinct blocks. A choice conflicts with at most
three choices counting itself if consecutive blocks conflict. Apply
Lemma~\ref{lem:conflict} to the seven choices at each vertex.

\subsection{The layers used in the construction}\label{sub:widths}

Put $h=60$ and take the parameters of Lemma~\ref{lem:layer} in the
order given there. Take $q_0$ so large that $D=\lfloor\sqrt{q_0}\rfloor$
satisfies Lemma~\ref{lem:ball}, $2D\le q_0$ and
$q_0^4+1\le D^{10}$. We will use auxiliary graphs of maximum degree
$O(t+T+D_0)$, with an absolute implied constant. We may assume this
bound is at most $q_0^4$. Choose a sufficiently large even integer
$\ell$ with $\ell\ge10^5$ and $\beta\ell$ sufficiently large compared
with $h^2$. Put
\[
             n_A=\ell,\qquad n_B=\ell^2,\qquad L=\ell(n_B+1).
\]
For each $s\in\{A,B\}$ we shall run paths through $L+1$ layers,
called \emph{columns}, and join the last column to the ordinary cycles.
The table specifies disjoint layers of total width $p_0$, using its
first two rows once for each $s\in\{A,B\}$. The common unit $u$ is
chosen to give this total, and $z=h\ell u$.
\begin{center}
\begin{tabular}{lll}
\hline
Layer & Number & Width of each\\
\hline
Columns $C_{s,0},\ldots,C_{s,L}$ & $L+1$ & $n_su$\\
Ordinary cycles $O_{s,i}$, $i\in[n_s]$ & $n_s$ & $hu$\\
Gates $G_i$, $i\in[n_B]$ & $n_B$ & $h^2u$\\
Switches $Z_1,Z_2$ & $2$ & $z$\\
Layers for the trees & $15\cdot64$ & $2z$\\
\hline
\end{tabular}
\end{center}
Subdivide the last column
$C_{s,L}$ into layers $Y_{s,i}$ of width $u$ for $i\in[n_s]$.
Write $\cO=\bigcup_{i=1}^{n_A}O_{A,i}$, a layer of width $z$.
The two switch layers and all the tree layers form the \emph{reserve},
of width $\rho=1922z$.

Apply Lemma~\ref{lem:layer} with the classes given by the two sides
of these layers, using the subdivision at the last column. Make the
requests of Section~\ref{sub:requests} for all unions and combinations
of sides used below. These are finitely
many requests fixed independently of $d$. We may decrease $\gamma$
and increase $d_0$ to cover both values of $p_0$. From now on $a,j,k$
have the values in~\eqref{eq:scale} with $g$ as in~\eqref{eq:M}.

By a \emph{reference matching} on a layer we mean a perfect matching
in its support in \layerprop{a}, fixed in advance.
For disjoint layers $U,W$ of the same width we also use a reference
matching between them, namely the union of reference matchings on
$U^+\cup W^-$ and $U^-\cup W^+$.

\subsection{Attaching the last columns}\label{sub:attach}

Here is why Lemma~\ref{lem:lists} will apply to each packing.
Take a maximal packing of the required objects in a packing graph
$\Gamma$. If the expansion condition fails on the uncovered set
$R$, then by \layerprop{c}, $\Gamma[R]$ contains a nonempty subgraph
of order at most $m_*$ and minimum degree at least $q_0$. For packets we can then
apply Lemma~\ref{lem:packet}, and for cycles Lemma~\ref{lem:ball} with
$D=\lfloor\sqrt{q_0}\rfloor$. Thus the hypothesis holds if we allow
packets of size at most $B_*$ or cycles of length at most $Cg$, as
appropriate, for a sufficiently large fixed $C$. For the cycles we
can also require~\eqref{eq:ball} in any given graph $J$ containing
$\Gamma$ with $\Delta(J)+1\le D^{10}$. We use this observation in the
following order.

\localhead{Ordinary cycles and packets}
In each $O_{s,i}$ take a maximal packing of ordinary cycles as above
with $J=\Gamma$. Use the attachment argument following
Lemma~\ref{lem:lists} to join all vertices of $Y_{s,i}$ to distinct,
pairwise nonconsecutive vertices of these cycles. Call the joining
paths \emph{attachments}. A vertex of an ordinary cycle is
\emph{attached} if it is the end of an attachment, and \emph{free}
otherwise. Every edge of an ordinary cycle has a free end.
In each $Z_j$, $j=1,2$, take a maximal packing of packets.

\localhead{Gates}
Before choosing the gates, form a graph $J$ containing all the edges
that may occur in a short walk of $A$ once its links are expanded.
Start with the packing graphs in the gate layers, the ordinary cycles
of $A$, the attachments of $A$ each replaced by one edge, and the
reference matching on $C_{A,0}$. Add the following graphs for each
$r\in[L]$. Write $C'=C_{A,r-1}$ and $C''=C_{A,r}$. On the two layers
formed from opposite sides of $C',C''$ include the candidate graphs
in \layerprop{e} if $\ell\nmid r$ and the supports in
\layerprop{a} if $\ell\mid r$. When $r=i\ell$ and $i\in[n_B]$,
also include the supports in \layerprop{b} from $G_i\cup O_{A,i}$
to each of these two layers, omitting $O_{A,i}$ if $i>n_A$.

Each column belongs to at most two consecutive steps and each outside
layer occurs at just one of them. Thus $\Delta(J)=O(t+T+D_0)$,
independently of $\ell$. In each $G_i$ take a maximal packing of gates
satisfying~\eqref{eq:ball} for this $J$. Choose either perfect matching
on each gate as its default matching.

\localhead{Extensions}
In family $B$, for each $i\in[n_B]$ join the free vertices of the cycles in $O_{B,i}$
to distinct, pairwise nonconsecutive default pairs in $G_i$, using
the same attachment argument. Continue each path across its pair.
Call the resulting path an \emph{extension} and its final vertex
the \emph{tip}. The traversed pairs are the $B$-pairs. The remaining
default pairs are the $A$-pairs. In family $A$ the extension at each
free vertex is trivial, so the tip is the free vertex itself.

\section{Constructing the links}\label{sec:columns}

Fix a family $s\in\{A,B\}$. We use the layers of
Section~\ref{sub:widths}, writing $C_i$ for $C_{s,i}$.
The attachments already join $C_L$ to the ordinary cycles. We shall
connect successive columns and pair the vertices of $C_0$ by disjoint
\emph{return paths}. Their interiors will avoid the columns, short
cycles, attachments and extensions. For $A$ use a reference matching
on $C_0$. For $B$ the return paths will cover the frozen vertices and
the unused vertices of the reserve. We construct them in
Section~\ref{sec:finish} before choosing the last matchings for $B$.

\subsection{One step between columns}

For $r\in[L]$, step $r$ connects $C=C_{r-1}$ and $D=C_r$. It uses
two matchings, one for each choice of opposite sides of the columns.
If $\ell\nmid r$, the step is \emph{straight}. We use perfect matchings
on $C^+\cup D^-$ and $C^-\cup D^+$ from \layerprop{e},
postponing their choice. We call the edges of these matchings
\emph{straight edges}.

If $\ell\mid r$, the step is an \emph{insertion}. We may insert
three kinds of objects from outside the columns, all mutually disjoint.
These are a set $I$ of unused vertices, a matching $\Pi$ of $A$-pairs
and a set of tips which we split into $F_1,F_2$. Let $V(\Pi)$ be the
set of ends of $\Pi$. Take perfect matchings on
\begin{equation}\label{eq:insert}
 C^+\cup D^-\cup I\cup V(\Pi)\cup F_1
 \qquad\text{and}\qquad C^-\cup D^+\cup I\cup F_2 ,
\end{equation}
using no edge between outside vertices. We justify their existence
below. At the last step $r=L$ all outside sets are empty.

Each vertex of $I$ has one neighbour in each column. Each tip is
attached to just one column. The negative end of each pair in $\Pi$
is joined to $C^+$ and its positive end to $D^-$. Restoring the pairs therefore gives paths from $C$ to $D$ and
single edges from columns to tips. Figure~\ref{fig:step} illustrates
these possibilities.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.86cm,line cap=round]
 \node at (0,3.8) {$C$};
 \node at (5.2,3.8) {$D$};
 \foreach \i in {0,1,2,3}{
   \fill[ink] (0,\i) circle (2pt);
   \fill[ink] (5.2,\i) circle (2pt);
 }
 \draw[pairblue,line width=1.15pt] (0,3)--(5.2,3);
 \draw[pairblue,line width=1.15pt] (0,2)--(2.6,2);
 \draw[pairred,dashed,line width=1.15pt] (2.6,2)--(5.2,2);
 \fill[ink] (2.6,2) circle (2pt) node[above] {$v\in I$};
 \draw[pairblue,line width=1.15pt] (0,1)--(1.9,1) (3.3,1)--(5.2,1);
 \draw[ink,line width=1.3pt] (1.9,1)--(3.3,1);
 \fill[ink] (1.9,1) circle (2pt) node[above] {$x$};
 \fill[ink] (3.3,1) circle (2pt) node[above] {$y$};
 \draw[pairblue,line width=1.15pt] (0,0)--(1.8,0);
 \draw[pairred,dashed,line width=1.15pt] (3.4,0)--(5.2,0);
 \fill[ink] (1.8,0) circle (2pt) node[above left=1pt] {$f_1\in F_1$};
 \fill[ink] (3.4,0) circle (2pt) node[above right=1pt] {$f_2\in F_2$};
 \foreach \i in {0,1,2,3} \node[left] at (0,\i) {$+$};
 \foreach \i in {1,3} \node[right] at (5.2,\i) {$-$};
 \foreach \i in {0,2} \node[right] at (5.2,\i) {$+$};
 \node[anchor=west] at (6.25,3) {A direct edge};
 \node[anchor=west] at (6.25,2) {A vertex used twice};
 \node[anchor=west] at (6.25,1) {An $A$-pair $xy$};
 \node[anchor=west] at (6.25,0) {Two tips used once each};
\end{tikzpicture}
\caption{Examples of the connections in~\eqref{eq:insert}.
Signs mark the sides of the column vertices. Blue solid and red
dashed edges belong to the first and second matchings, respectively.
The edge $xy$ in the third row is added separately.}
\label{fig:step}
\end{figure}

\subsection{Dividing the tips between the two matchings}

Consider the insertion at $r=i\ell$, $i\in[n_B]$. In family $A$ take
$\Pi$ to consist of the $A$-pairs of $G_i$. In family $B$ take
$\Pi=\varnothing$. If $i>n_s$, which is possible only in family $A$,
there are no other objects to insert. For the first matching use \layerprop{d} with outside layer $G_i$.
The pairs
themselves give the walks, so $b+\sum_J m_Jp_J\le 2h^2u\le
\beta n_Au$. For the second use a reference matching.

Assume henceforth that $i\le n_s$ and put $O=O_{s,i}$, $Y=Y_{s,i}$.
Use all the tips from $O$. Let $I$ consist of the vertices of $O$
on neither an ordinary cycle nor an attachment. In family $B$ add to
$I$ the vertices of $G_i$ on neither a gate nor an extension.

To use \layerprop{d} twice we need two pairings across the sides.
Each must cover $I$ and together they must cover each tip just once.
We obtain both from Lemma~\ref{lem:cancel}. The table gives the
two multigraphs for that lemma. Count each edge of a path separately.
For this calculation only, fix either perfect matching on each
ordinary cycle as its default matching.
\begin{center}
\begin{tabular}{@{}p{.36\linewidth}p{.58\linewidth}@{}}
\hline
Red edges & Blue edges\\
\hline
One reference matching on $Y$ & All paths from $Y$ to the ordinary cycles\\
Two copies of a reference matching on $O$ & The default edges of the
ordinary cycles\\
Two copies of a reference matching on $G_i$ (only for $B$) &
All extensions including their $B$-pairs, and two copies of every
$A$-pair (only for $B$)\\
\hline
\end{tabular}
\end{center}

At a vertex of $Y$ both degrees are one. At an interior vertex of an
attachment and at an attached vertex of an ordinary cycle both are two.
In family $A$ a free vertex has one unused red end. In family $B$ the
extension uses this end and leaves one unused red end at its tip.
The two copies of an $A$-pair account for both red ends at each of
its vertices. Thus the red degree minus the blue degree is two on $I$,
one on the tips and zero elsewhere.

The two matchings of Lemma~\ref{lem:cancel} therefore cover
$I\cup F_1$ and $I\cup F_2$ for a partition $F_1,F_2$ of the tips.
Indeed, a vertex of degree two in their union occurs once in each
matching. In $A$ add the pairs of $\Pi$ to the first pairing, using
the pairs themselves as walks in the packing graph of $G_i$.

Take $O\cup G_i$ as the outside layer. The walks certify the two
pairings, so they may use edges already in the construction.
They use only reference matchings, packing graphs and supports
between $Y,O,G_i$. They avoid
both columns since $i\ell<L$. Each support is used with bounded
multiplicity, since the attachments are disjoint and so are the
extensions. Thus the left side of~\eqref{eq:budget} is $O(h^2u)$.
The receiving layers each have width $n_su\ge\ell u$, and we chose
$\beta\ell$ sufficiently large compared with $h^2$. This gives both
matchings in~\eqref{eq:insert}.

\subsection{Excluding short walks}

\localhead{Identifying the links}
For the moment fix the return paths and take arbitrary straight
matchings. In the resulting graph omit the $A$-pairs and the ordinary
cycle matchings. Retain the $B$-pairs within their extensions in $B$. The vertices of degree
one are precisely the link ends specified in Section~\ref{sec:long}.
Indeed, an ordinary vertex is reached by an attachment if it is
attached and by way of its tip otherwise. In $A$ each end of an
$A$-pair is reached by one insertion edge.

Along any resulting path the column index moves in one direction
until the path ends or returns through column zero, where it changes
direction once. At the last column the path must reach an ordinary
cycle. Thus there is no separate cycle and these paths are the links.
Restoring an $A$-pair preserves the direction of travel through its
insertion. Before reaching an ordinary cycle we can therefore traverse
at most $2L$ such pairs. Put $L_0=2L+3$. In the terminology of
Lemma~\ref{lem:long}, every $L_0$ consecutive steps query an ordinary
bit. In $B$ every step does so.

Assign each link end the index of its insertion step or the index $L$
for a last-column attachment. Different indices are at least $\ell$
apart. Ends of the same index can be joined only by way of the return
at column zero, since the two matchings at an insertion use each column
vertex just once. Thus every link uses at least $\ell-1$ and at most
$2L$ straight edges.

\localhead{Choosing the straight matchings}
For this argument replace each attachment, each nontrivial extension
and each return path by a single edge. Include these edges, both
matchings at every insertion, the edges of the ordinary cycles and,
in $A$, all $A$-pairs among the fixed edges in \layerprop{e}.
They have maximum degree at most four. Each vertex belongs to at most two layers
for straight matchings, one for each neighbouring column.

Consider a violation of the short walk condition in
Section~\ref{sec:long}. Expand its $m$ links, keeping the replacements
just made. The straight edges are distinct and their number $r$
satisfies
\[
       (\ell-1)m\le r\le 2Lm\le 8Lj\le\sqrt g ,
\]
where the last inequality holds for sufficiently large $g$.
To see that at most $2r$ fixed edges are used, split the columns at
indices divisible by $\ell$. A link traversing $\lambda$ intervals
between successive such indices, counted with multiplicity, uses
$\lambda(\ell-1)$ straight edges. It meets at most $\lambda+2$
insertions of at most three edges each and uses at most three edges
arising from the replacements. Here $\lambda\ge1$. Summing this bound
and adding the $m+2$ other edges gives at most $3r/(\ell-1)+10m+2\le2r$.

Since $m\ge1$, we may take $\mathcal R_r=\varnothing$ for
$10^5-1\le r<\ell-1$. For $\ell-1\le r\le\sqrt g$ put the following
pairs in $\mathcal R_r$. Always forbid equal ends. If $r\ge(\ell-1)a$, also forbid ends on the same short
cycle. In $A$ additionally forbid ends on the same gate at distance
at most $3r$ in the graph $J$ of Section~\ref{sub:attach}.
Every violation of (iii) is covered, since all edges of the expanded
walk in $A$, after the replacements above, lie in $J$ and its length
is at most $3r$. For a given end, the second restriction contributes
at most $O(g)$ partners when it applies, and the third contributes
at most $500(1+3r)$ by~\eqref{eq:ball}. Their total, including the
end itself, is at most $2^r$, since $r\ge\ell-1$ and
$a=\lceil\log_2 g\rceil$. \layerprop{e} now gives all
straight matchings at once. This proves the short walk condition, so
Lemma~\ref{lem:long} applies to the family under consideration.

\section{Connecting the switches and completing the cycle}\label{sec:finish}

We now prove Theorem~\ref{thm:main}, assuming the partition lemma.
Complete family $A$ by Section~\ref{sec:columns} and
Lemma~\ref{lem:long}. We first cut the cycles so that the two ends of
each cut can be sent to different switches. Only after joining the
switches will we use the remaining vertices to complete family $B$.

\subsection{Choosing both ends of a cut}

Recall that $\cO$ is the union of the ordinary cycle layers of $A$
and has the same width as each switch layer. Use a reference matching
on $\cO^+\cup Z_1^-$ and one on $\cO^-\cup Z_2^+$. For a chosen
ordinary matching edge $e$ in $A$, let $v_1(e)$ and $v_2(e)$ be the
partners of its positive and negative ends, respectively. These
vertices are distinct over all the edges $e$.

For each cycle of $A$, choose a direction and write $m>k^2$ for
its length in steps. Divide it into $\lceil3m/k\rceil$ consecutive
intervals with lengths differing by at most one. Each interval has
between $k/5$ and $2k/5$ steps for large $k$. List the ordinary
matching edges traversed in each interval. The lists are disjoint
and each has size at least
$\lfloor k/(5L_0)\rfloor\ge k/(6L_0)>9B_*^2$, since
$k=\lceil g^{10}\rceil$ and $B_*=O(g^4)$.

First replace every entry $e$ by $v_1(e)$ and make $3B_*$
copies of each list. Any $s$ copies come from at least $s/(3B_*)$
original lists and so have at least $3B_*s$ distinct entries.
Apply Lemma~\ref{lem:lists} in $Z_1$ with the packets as blocks.
For every interval we obtain $3B_*$ different candidate edges,
with disjoint paths from their first specified vertices to distinct
packets. Next, in $Z_2$ list just the vertices $v_2(e)$ for these
candidates, one list per interval. These lists are disjoint and have
size $3B_*$. A second application of Lemma~\ref{lem:lists} chooses
one candidate per interval and gives disjoint paths to distinct
packets in $Z_2$.

Delete the chosen edge in each interval. The resulting paths now
form the family $A$ of Lemma~\ref{lem:gate}, with the ends of the
deleted edges as roots. Between consecutive cuts there are fewer
than $k$ steps, since the intervening path lies in two adjacent
intervals. By Lemma~\ref{lem:long}, each such path contains at most
one $A$-pair from any given gate.

From each root follow its reference edge, the chosen path to a
packet and an access inside the packet to a switch. The resulting
accesses are disjoint. There are two selected switches per cut,
hence a positive even number of them. At each such switch call the
three terminals still unused its \emph{exits}.

\subsection{Connecting the switches}

It remains to pair the three exits at every switch so that the
pairing connects the switches. We use the following theorem of
Chen, Folz and Shan. A tree is \emph{subcubic} if its maximum degree
is at most three.

\begin{theorem}[{\cite[Theorem 2.5]{CFS}}]\label{thm:exit}
Designate three exits in each of a positive even number of disjoint
switches. Suppose fifteen subcubic trees contain all exits as leaves,
are pairwise disjoint outside the exits and avoid every other switch
vertex. Their union contains disjoint paths of length at least two
pairing the exits and connecting the switches.
\end{theorem}

Partition the $15\cdot64$ tree layers into fifteen ordered groups
of $64$ layers, one group for each tree. For a fixed group, precede
its layers by $Z=Z_1\cup Z_2$. Take reference matchings between
consecutive layers, all of width $2z$. The last $64$ layers split into
paths on $64$ vertices each, and every vertex of $Z$ is matched
to a different first vertex. Keep a matching edge out of $Z$ only
at an exit.

On the union of the last $64$ layers take the support of
\layerprop{a}. Contract each of the $64$-vertex paths
and take the support edges between paths, keeping parallel edges.
Declare two edges to conflict when they have a common end before
contraction. Each conflicts with at most $4t$ edges counting itself.
For a partition into $p\ge2$ parts, each part and its complement
contain at least $64$ original vertices. At least $32t$ edges leave
each part, so at least $16tp>2(4t)(p-1)$ edges cross the partition.
Lemma~\ref{lem:conflict} gives a spanning tree whose edges form a
matching before contraction.

Expanding the paths gives a tree of maximum degree at most three,
with the first vertex of each path of degree at most two. Attach
the exits by the retained matching edges. Repeating this construction
on the fifteen disjoint collections of layers gives the trees of
Theorem~\ref{thm:exit}. They avoid the interiors of the accesses,
which are in the switch layers. Keep the paths pairing the exits
given by the theorem and call them \emph{exit paths}. A vertex of
the reserve is \emph{released} if it lies outside all the chosen
switches, accesses and exit paths. All other vertices of the reserve
are \emph{used}.

\subsection{Returning through the unused vertices}

We must cover all released vertices and all frozen vertices, without
changing any of the connections just made. We put them into the
return paths of $B$.

Temporarily choose a state for each switch. For every edge $xy$ deleted from
a cycle of $A$, let $x',y'$ be the vertices of the reserve matched
to $x,y$ at the start of their accesses. Add an auxiliary edge $x'y'$,
represented by the walk $x'xyy'$. It joins opposite sides. With the
portions of the accesses in the reserve, the switch states and the
exit paths, these auxiliary edges give degree two at every used
vertex of the reserve and zero at every released vertex. Use this
graph as the blue graph in Lemma~\ref{lem:cancel}. For the red graph
take two copies of a reference matching on each reserve layer.
The lemma gives a pairing of two copies of every released vertex
across the sides, with walks certifying the pairing. The auxiliary
edges can now be discarded and the states of the switches are free
again.

For each frozen vertex $v$ take $2-d_{M_0}(v)$ copies.
Their numbers on the two sides agree by~\eqref{eq:frozen}.
Apply \layerprop{d} to column $C_{B,0}$ with the reserve
as the outside layer, enlarged by the frozen vertices. The walks used
above involve the graphs $\Gamma$ in the switch and ordinary layers of
$A$, the reference matchings from $\cO$ to the switch layers, and
the supports and reference matchings of the reserve. The fifteen
trees used only their own supports and matchings. Each support has
bounded multiplicity and the sum of their widths, counting those
multiplicities, is $O(\rho)$. In particular, the walks $x'xyy'$ use
each deleted edge only once. As $\rho/(\ell^2u)=1922h/\ell$,
\eqref{eq:budget} holds.

Identify each copy with its original. A vertex represented twice
now has two distinct neighbours in $C_{B,0}$, and an end of $M_0$
has one. Add the edges of $M_0$, even those with both ends on the
same side. Each component is now a return path of length one, two
or three with both ends in $C_{B,0}$. Together they cover the column,
all released vertices and all frozen vertices. The edges of $M_0$
are the only edges between frozen vertices.

\subsection{Opening the gates}

Now construct the links of $B$ by Section~\ref{sec:columns} and
apply Lemma~\ref{lem:long} to its ordinary cycles. For each cycle in
$B$ list all the $B$-pairs on it. Each ordinary matching edge has
a free end, and distinct such edges give different free vertices.
Their extensions traverse distinct $B$-pairs on this cycle. Thus
each list has more than $k^2$ entries.

Two entries conflict if their gates coincide or some path of the
cut family $A$ contains an $A$-pair of each gate. A gate meets
$O(g)$ such paths, each path meets at most $k$ gates, and each gate
contributes $O(g)$ entries altogether. Thus an entry conflicts
with $O(g^2 k)=o(k^2)$ entries. Lemma~\ref{lem:conflict} selects
one entry from each list without conflict. Since each path of
$A$ meets any one gate at most once, the selected gates satisfy
Lemma~\ref{lem:gate}.

Open these gates. By Lemma~\ref{lem:gate}, the resulting paths pair
the roots. Appending their accesses gives paths pairing the remaining
terminals. Each has the two roots as internal vertices. The exit
paths already connect all the switches and have nonempty interiors
by Theorem~\ref{thm:exit}.

To check coverage, each column vertex belongs to a link. Each vertex
of an ordinary cycle layer lies on a cycle, an attachment or an
insertion. In a gate layer, the default pairs were divided between the
two families, and all remaining vertices were used in extensions or
insertions of $B$. The return paths of $B$ cover the frozen vertices
and precisely the released part of the reserve. Thus the switches
and their joining paths cover every retained lift.

Lemma~\ref{lem:merge} now gives a single cycle. Opening the gates and
changing switch states leave the edges incident with the frozen
vertices unchanged. Projecting the retained lifts to their original
vertices therefore gives a Hamilton cycle in $(G-X_0)+M_0$ inducing
exactly $M_0$ on $S_0$. The reduction in Section~\ref{sub:reduce}
proves Theorem~\ref{thm:main} subject to Lemma~\ref{lem:layer}.\qed

\section{Testing all cuts at once}\label{sec:tests}

It remains to prove Lemma~\ref{lem:layer}. We begin with the
matching problem behind \layerprop{d}. Let $J$ be a proposed support
on a layer $U$. For $S\subseteq U^+$ put $Y=S\cup N_J(S)$.
If $J$ were $t$-regular, counting edges at $S$ and at $N_J(S)$
would give
\[
 t\big(|N_J(S)|-|S|\big)=e_J(Y,U\setminus Y).
\]
Indeed, every edge of the cut joins $N_J(S)$ to $U^+\setminus S$.
Thus a lower bound on the cut gives room in Hall's inequality for
the extra vertices in \layerprop{d}. We prove the corresponding
bound for the sampled graph in Section~\ref{sec:extend}.

Our supports will be only approximately regular. Adding the individual
degree errors over $Y$ could swamp the right side when the cut is small.
Instead we estimate the difference between the errors on the two sides
of the bipartition. We need this estimate for every cut at once.

A union bound over cuts would introduce the order of the graph.
We reduce the problem to counting a family of vectors through one
prescribed coordinate. We use different edge weights for taking local
averages and for measuring cuts. This distinction will allow us to
apply vertex-transitivity in Section~\ref{sec:weights}.

\subsection{Counting irreducible vectors}\label{sub:count}

A cut assigns each vertex a bit. Along any list of ordered pairs
the differences of these bits form a vector with entries in
$\{-1,0,1\}$. We first give a counting lemma for such vectors (cf.~\cite{Buc}).

Let $I$ be a finite index set. For $x,y\in\R^I$ put
$\avg{x}{y}=\sum_{i\in I}x_iy_i$ and $\norm{x}^2=\avg{x}{x}$.
The \emph{support} of $x$ is the set of indices with $x_i\ne0$.
Let $Q$ be a sum of squares of real linear forms on $\R^I$. Suppose
there are constants $C,\delta$ such that for all $x\in\R^I$,
\begin{equation}\label{eq:Q}
 2x_i^2\le Q(x)\quad(i\in I),\qquad
 \delta\norm{x}^2\le Q(x)\le C\norm{x}^2,\qquad 0<\delta\le1 .
\end{equation}
Call a nonzero $x\in\{-1,0,1\}^I$ \emph{irreducible} for $Q$
if, whenever its support is partitioned into $r+1$ nonempty sets
with $r\ge1$, the restrictions $w_1,\ldots,w_{r+1}$, extended by
zero, satisfy
\[
                         \sum_b Q(w_b)\ge Q(x)+r .
\]
The term $r$ lets us test an inequality on the irreducible vectors
alone. Take real coefficients $c_i$ and a function
$\psi\colon\{-1,0,1\}\to\R$ with $\psi(0)=0$. Write
$Z(x)=\sum_i c_i\psi(x_i)$. Suppose $|Z(x)|\le\eta(Q(x)-1)$ on
irreducible vectors, where $\eta>0$. For any other nonzero vector
in $\{-1,0,1\}^I$, choose a partition violating the displayed
inequality. Induction on the size of the support gives
\[
 |Z(x)|\le\sum_b|Z(w_b)|\le
 \eta\bigg(\sum_b Q(w_b)-(r+1)\bigg)<\eta(Q(x)-1).
\]

\begin{lemma}\label{lem:count}
For $K\ge2$ and fixed $i_0\in I$, the number of irreducible vectors
$x$ with $Q(x)\le K$ and $x_{i_0}\ne0$ is at most
$\exp\{O_C(K\log(2/\delta))\}$.
\end{lemma}

\begin{proof}
Let $\cX$ be the family being counted and assume it is nonempty.
Choose $x\in\cX$ uniformly. We reveal its coordinates one at a
time, predicting each answer. We shall count the mistakes and then
use their probabilities to bound $|\cX|$.

\localhead{Counting mistakes}
Let $z$ be the mean of the vectors consistent with the answers so far.
Initially $z=0$ since $\cX=-\cX$. At each step choose an unqueried
coordinate $i$ maximizing the conditional probability $q$ that
$x_i\ne0$. Predict the element of $\{-1,0,1\}$ nearest to $z_i$,
then reveal $x_i$. Start with $i_0$, for which $q=1$, and break all
other ties by fixed rules. Continue until every coordinate is known.

Whenever a class of possible vectors is split into subclasses, let
$z'$ be the mean in the subclass containing $x$. Conditional on the
old class, $\E z'=z$. Expanding squares gives
\[
          \E B(z'-z)=\E B(z')-B(z)
\]
for any sum of squares $B$ of linear forms. Summing over the successive
increments $h=z'-z$ gives
\begin{equation}\label{eq:increments}
                       \E\sum B(h)=\E B(x).
\end{equation}
On a mistake $|h_i|=|x_i-z_i|\ge1/2$, so $Q(h)\ge1/2$.
Taking $B=Q$ shows that the expected number of mistakes is at most $2K$.

\localhead{Mistakes when a nonzero answer is unlikely}
For $0<p\le\delta/4$ let $r_p$ count mistakes at steps with $q\le p$.
Start a new segment immediately before each such step, whether
or not we make a mistake. The first segment starts at $i_0$.
The rule uses only earlier answers, so~\eqref{eq:increments} also
holds when $h$ is the change in the mean over a whole segment.

Let $w$ agree with $x$ on the coordinates revealed in one segment
and vanish elsewhere. At its start, all unrevealed coordinates of
the mean have absolute value at most $p$, by the maximality of $q$
or because the initial mean is zero. At its end, each coordinate
in the segment is known. Thus $\avg{w}{h}\ge(1-p)\norm{w}^2$.
Summing over segments and using~\eqref{eq:increments} for
$B=\norm{\cdot}^2$, we have
\[
 \E\sum\norm{w-h}^2
   \le 2p\,\E\norm{x}^2\le 2pK/\delta .
\]

At a step with $q\le p$ we predict zero. A mistake therefore starts
a segment with $w\ne0$. As the first segment also has $w\ne0$, at
least $r_p+1$ of the vectors $w$ are nonzero. Their supports partition
the support of $x$, so irreducibility gives
$\sum Q(w)\ge Q(x)+r_p$. By~\eqref{eq:increments} and Cauchy--Schwarz,
\begin{align*}
 \E r_p
 &\le \E\sum\big(Q(w)-Q(h)\big)\\
 &\le 2\Big(\E\sum Q(h)\ \E\sum Q(w-h)\Big)^{1/2}
                  +\E\sum Q(w-h)\\
 &\le 2K\sqrt{2Cp/\delta}+2CpK/\delta .
\end{align*}

\localhead{Counting the vectors}
For $q=0$ the prediction is certain. Otherwise assign probabilities
proportional to $1,\delta q,\delta q$ to the prediction and the two
other answers, respectively. Products along answer sequences give numbers
$\nu(x)>0$ with $\sum_{x\in\cX}\nu(x)\le1$, since different
vectors give different answer sequences. A step contributes
$\log(1+2\delta q)\le2\delta q$ to $-\log\nu(x)$, plus
$\log(1/(\delta q))$ for a mistake. Put $p_j=2^{-j}\delta/4$ for integers $j\ge0$.
Each mistake costs at most $\log(4/\delta^2)$ extra, plus $\log 2$
for each $j$ with $q\le p_j$. Each $q$ is the conditional mean of
the square of the next answer, so $\E\sum q=\E\norm{x}^2\le K/\delta$.
The preceding bound on $\E r_p$ gives $\sum_{j\ge0}\E r_{p_j}=O_C(K)$.
Applying the arithmetic--geometric mean inequality to the $\nu(x)$
now gives
\[
 \log|\cX|\le \E[-\log\nu(x)]
 \le 2K+2K\log(4/\delta^2)+O_C(K).\qedhere
\]
\end{proof}

\subsection{From quadratic forms to tests on cuts}

We will need the following two facts about sums of squares, the
second in Section~\ref{sec:weights}. If $B=\sum_i L_i^2$ for linear forms in
$n$ variables, minimizing $B$ over some variables leaves a sum of squares
of linear forms. Also, if $h_i$ is the least nonnegative constant with
$L_i^2\le h_iB$ everywhere, then
\begin{equation}\label{eq:trace}
                                \sum_i h_i\le n .
\end{equation}
Indeed, for a variable $y$ that occurs, write $L_i=a_iy+b_i$,
$A=\sum_i a_i^2$ and $c=\sum_i a_i b_i/A$. Then
\[
             B=A(y+c)^2+B',\qquad B'=\sum_i(b_i-a_ic)^2 .
\]
This proves the first assertion by elimination. If $h'_i$ are the
corresponding constants for $B'$, Cauchy--Schwarz gives
$h_i\le a_i^2/A+h'_i$. Summing and using induction gives~\eqref{eq:trace}.

\localhead{Weighted cuts}
For a symmetric nonnegative matrix $W$ on a finite vertex set $V$,
a vector $f\in\R^V$ and $U\subseteq V$, put
\[
 \en_W(f)=\frac12\sum_{v,w}W_{vw}(f_v-f_w)^2,\quad
 d_W(v)=\sum_w W_{vw},\quad W(v,U)=\sum_{w\in U}W_{vw}.
\]
We identify a graph with its adjacency matrix and a cut with the
indicator $F$ of one side. Thus $\en_W(F)$ is the weight of the cut,
counting each edge once. Write $\ind_U$ for the indicator of a set
$U$, $\ind_v$ for that of $\{v\}$ and $\ind_{\mathcal A}$ for the
indicator of a condition $\mathcal A$. Write $W[U]$ for the matrix
obtained by setting entries outside $U\times U$ to zero.

From now on let $V=V(H)$, where $H$ is the bipartite graph of
Section~\ref{sec:layer}. Let $R$ be the transition matrix of the
uniform random walk on $H$, so $(Rf)_v=d^{-1}\sum_{w:\,vw\in E(H)}f_w$.
The prescribed forest no longer enters the argument. In
Sections~\ref{sec:tests}--\ref{sec:short} we use $P$ for a symmetric
stochastic matrix on $V$, so its entries are nonnegative and its row
sums are one. Write $\en(f)=\en_P(f)$.
Section~\ref{sec:weights} will choose $P$ so that adjacent vertices
have similar averages under $R$ whenever $\en(f)$ is small.

\localhead{A test on ordered pairs}
For an ordered pair $e=(v,w)$, write $\Delta_e f=f_v-f_w$.
For a cut $F$, the positive part of $\Delta_e F$ is one exactly
when $F_v=1$ and $F_w=0$. Thus it counts one direction across the cut.
In a sum over undirected edges, fix either orientation of each edge
and put $W_e=W_{vw}$. A \emph{test} consists of a list
$(a_i,b_i)_{i\in I}$ of ordered pairs, real coefficients $c_i$,
weights $0<\delta\le w_i\le1$ and a number $\tau>0$. Pairs may repeat.
Write $B$ for the set of their ends and $\Delta_i f=f_{a_i}-f_{b_i}$.
We require
\[
             (\Delta_i Rf)^2\le\tau \en(f)
                    \qquad(i\in I,\ f\in\R^V).
\]
For a cut $F$ we want to control a weighted sum of its directed
crossings. The reduction in Section~\ref{sub:count} may split
$(\Delta_i F)_{i\in I}$ into vectors that no longer come from cuts.
For an arbitrary $u\in\R^I$ we therefore allow an error in representing
$u_i$ by differences of one function $f\in\R^V$. Define
\begin{equation}\label{eq:cost}
 Q(u)=\sum_i w_i u_i^2+
 32\min_f\left\{\tau \en(f)+\sum_{v\in B}(f_v-(Rf)_v)^2+
                      \sum_i(u_i-\Delta_i f)^2\right\}.
\end{equation}
By elimination this is a sum of squares of linear forms in $u$.
Taking $f=0$ gives $Q(u)\le33\norm u^2$. The four terms
$u_i-\Delta_i f$, $f_{a_i}-(Rf)_{a_i}$, $\Delta_i Rf$ and
$(Rf)_{b_i}-f_{b_i}$ sum to $u_i$. Hence $u_i^2$ is at most four
times the sum of their squares by Cauchy--Schwarz, and so at most
eight times the expression in braces, even if $a_i=b_i$.
Thus $2u_i^2\le Q(u)$, giving~\eqref{eq:Q} with $C=33$.

Set $\psi(s)=\max\{s,0\}$. Suppose
$|\sum_i c_i\psi(u_i)|\le\eta(Q(u)-1)$ on all irreducible vectors.
By the reduction before Lemma~\ref{lem:count}, this holds for all
nonzero $u\in\{0,1,-1\}^I$. Use $u_i=\Delta_i F$ and take $f=F$
in~\eqref{eq:cost}. We obtain, also when $u=0$,
\begin{equation}\label{eq:cuttest}
 \abs{\sum_i c_i\psi(\Delta_i F)}
 \le \eta\left(\sum_i w_i|\Delta_i F|+32\tau \en(F)
                +32\sum_{v\in B}(F_v-(RF)_v)^2\right).
\end{equation}
Applying~\eqref{eq:cuttest} also to $1-F$ and adding or subtracting
the two sums gives the same bound with $2\eta$ for $|s|$ or $s$
in place of $\psi(s)$. The endpoint term counts each vertex
only once, irrespective of the number of pairs containing it.

\subsection{Independent choices}

Suppose a real random variable $Z$ is determined by finitely many
independent choices. With all other choices fixed, compare two independent
values of choice $i$. Suppose the absolute difference of the two values
of $Z$ is at most $b$ and its expectation is at most $a_i$, uniformly
in the fixed choices. Put $a=\sum_i a_i$. For $b,z>0$ we have
\begin{equation}\label{eq:tail}
        \Pr(|Z-\E Z|>z)\le 2\exp\{-z^2/(4b(a+z))\}.
\end{equation}
Indeed, expose the choices in order. Conditional on the earlier
answers, the increment $D_i$ in the conditional mean has mean zero,
$|D_i|\le b$ and $\E|D_i|\le a_i$. For the last two bounds, compare
the next answer to an independent answer, using identical later choices,
and average. Thus $\E D_i^2\le ba_i$. For $|\theta|b\le1$,
$e^x\le1+x+x^2$ for $|x|\le1$ gives $\E e^{\theta D_i}\le e^{\theta^2 ba_i}$.
Taking conditional expectations in reverse order bounds
$\E e^{\theta(Z-\E Z)}$ by $e^{\theta^2 ba}$. Use
$\theta=\pm z/(2b(a+z))$ and Markov's inequality.

\localhead{Choosing all coefficients at once}
In a finite family of tests let only the coefficients $c_i$ depend
on a common collection of independent random variables, called
\emph{inputs}. We keep $\psi(s)=\max\{s,0\}$. For $r\ge2$ impose
the following conditions.
\begin{itemize}
\item Each test has $w_i\ge r^{-32}$. Each $c_i$ depends on at most
$r^{32}$ inputs, and each input occurs in at most $r^{32}$ coordinates
over all tests.
\item For each test and each irreducible $u$, there is a set of
inputs, possibly empty, such that after fixing them arbitrarily,
$Z=\sum_i c_i\psi(u_i)$ has mean zero in the remaining inputs and
satisfies the hypotheses of~\eqref{eq:tail} with $b=O(1/r)$ and
$a=O(Q(u))$. The constants are uniform over all tests and vectors.
\end{itemize}

For each test and each irreducible $u$, let $E$ be the bad event
$|Z|>r^{-1/4}(Q(u)-1)$. Give it weight $x_E=2\Pr(E)\exp(Q(u))$.

\begin{lemma}[Simultaneous selection]\label{lem:select}
Under these conditions, for sufficiently large $r$ we can satisfy
\eqref{eq:cuttest} for every test and every cut with $\eta=r^{-1/4}$.
The bad events satisfy~\eqref{eq:lll} with $\lambda=r^{-320}$ and
use total weight at most $r^{-640}$ per input.
\end{lemma}

\begin{proof}
Since $Q(u)\ge2$, \eqref{eq:tail} bounds the conditional and hence
the unconditional probability of $E$ by $2\exp(-c\sqrt r\,Q(u))$
for a constant $c>0$.
At an input, sum first over its at most $r^{32}$ coordinates and then
over $m=\lceil Q(u)\rceil$. Lemma~\ref{lem:count} with
$\delta=r^{-32}$ bounds the weight sum by
\[
 4r^{32}\sum_{m\ge2}
      \exp\{O(m\log r)+m-c\sqrt r\,(m-1)\}<r^{-640}.
\]
Only inputs at nonzero coordinates need to be counted, including
any such inputs fixed for the conditional estimate. Their number is
at most $r^{32}\norm u^2\le r^{64}Q(u)$. Thus
$(1-r^{-320})^{|D_E|}\ge\exp(-2r^{-256}Q(u))$, proving~\eqref{eq:lll}.
Avoiding all the bad events gives~\eqref{eq:cuttest}. The difference
between $r^{-640}$ and $r^{-320}$ allows us to impose further
conditions in Sections~\ref{sec:groups} and~\ref{sec:short}.
\end{proof}

\section{An invariant choice of edge weights}\label{sec:weights}

To use an edge $vw$ in a test we must control the difference
$(Rf)_v-(Rf)_w$. A bound for a typical edge would not suffice.
For instance, two large cliques joined by a perfect matching form
a vertex-transitive graph in which the matching edges can behave
quite differently from the others. We use vertex-transitivity to
choose weights that give a bound on every edge at once.

Call a symmetric stochastic matrix $\Omega$ on $V$ an \emph{invariant
walk} if $\Omega_{vw}=0$ for $vw\notin E(H)$ and
$\Omega_{\phi(v)\phi(w)}=\Omega_{vw}$ for every automorphism $\phi$
of $H$. For such a walk and $0<\mu<1/2$ put
\[
                  P=(1-\mu)R+\mu\Omega,\qquad \en(f)=\en_P(f).
\]
Write $\norm{f}_\infty=\max_{v\in V}|f_v|$ and identify a constant
with the vector having that value at every vertex.

\begin{lemma}\label{lem:smooth}
There is an invariant walk $\Omega$ such that for all $0<\mu<1/2$
and $f\in\R^V$,
\begin{equation}\label{eq:smooth}
       \big((Rf)_v-(Rf)_w\big)^2\le\frac{54}{\mu d}\en_P(f)
                    \qquad(vw\in E(H)).
\end{equation}
For every cut $F$ there is a bit $\zeta$ such that
\begin{equation}\label{eq:constant}
        \norm{RF-\zeta}_\infty\le \frac{10^5}{\mu d} \en(F).
\end{equation}
If $\en(F)\le\mu d/10^5$, at most $5\en(F)$ vertices have $F_v\ne\zeta$.
\end{lemma}

\begin{proof}
For any invariant walk $\Omega$ put
$B_\Omega(f)=\en_R(f)+\en_\Omega(Rf)$. For an edge $e$ let
$c_e(\Omega)$ be the least nonnegative constant satisfying
\[
                 (\Delta_e Rf)^2\le c_e(\Omega)B_\Omega(f)
                 \qquad(f\in\R^V).
\]
We first bound the weighted average of the $c_e(\Omega)$ for every
$\Omega$. We then choose $\Omega$ to make their maximum small.

\localhead{The weighted average}
We have $c_e(\Omega)\le3d$. Indeed, any neighbour of one end
of $e$ is within distance three of every neighbour of the other.
By Cauchy--Schwarz along a shortest path, the squared difference
of their values is at most $3d\en_R(f)$. Average over both neighbours.

Write $n=|V(H)|$. For each $e=xy$ test the summand
$R_e(\Delta_e f)^2$ of $\en_R$ at $f=\ind_x-\ind_y$.
Here $\en_R(f)=2+2/d$ and
$\en_\Omega(Rf)\le2\norm{Rf}^2\le4/d$. The constant $h_i$
in~\eqref{eq:trace} for this summand of $B_\Omega$ is thus at least
$2d R_e/(d+3)$. The summands of $\en_\Omega(Rf)$ have constants
$\Omega_e c_e(\Omega)$. Counting edges once, we obtain
\[
 \sum_e\Omega_e c_e(\Omega)
    \le n-\frac{2d}{d+3}\sum_e R_e=\frac{3n}{d+3}.
\]

\localhead{A bound on every edge}
Since $\sum_e\Omega_e=n/2$, the weighted average is at most
$b=6/(d+3)$. We give more weight in the next round to edges on
which the bound has been exceeded. Start with $s_e=0$ for all $e$.
At each round take $\Omega_e$ proportional to $s_e$, using $R$
when all $s_e$ vanish, and update
\[
                 s_e\ \longleftarrow\ \max\{0,s_e+c_e(\Omega)-b\}.
\]
This is well defined by induction. Indeed, $c_e(\Omega)$ is constant
on each orbit of edges under the automorphisms of $H$, and hence so
is $s_e$. By vertex-transitivity the sum of the $s_e$ at a vertex
is independent of the vertex. Dividing by this common sum when it is
positive gives an invariant walk.

The weighted average bound gives $\sum_e s_e(c_e(\Omega)-b)\le0$.
Squaring the update therefore shows that $\sum_e s_e^2$ increases
by at most $\sum_e(c_e(\Omega)-b)^2=O_H(1)$. After $m$ rounds, on each edge
the average of the $c_e(\Omega)$ is at most
$b+s_e/m\le b+O_H(m^{-1/2})$. Take $m$ large enough to make this
at most $6/d$. For the average walk $\bar\Omega$ the same bound
holds for $c_e(\bar\Omega)$. To see this, average
$|\Delta_e Rf|\le\sqrt{c_e(\Omega)B_\Omega(f)}$ and apply
Cauchy--Schwarz.

Use this average for $\Omega$. Averaging squared differences gives
$\norm{f-Rf}^2\le2\en_R(f)$. Thus
\[
 \en_\Omega(Rf)\le 2\en_\Omega(f)+4\norm{f-Rf}^2
             \le 2\en_\Omega(f)+8\en_R(f).
\]
As $\mu\le 1-\mu$, we have $\mu B_\Omega(f)\le9\en(f)$,
proving~\eqref{eq:smooth}.

\localhead{Small cuts}
For a cut $F$ observe that
$\sum_v|F_v-(RF)_v|=2\en_R(F)\le4 \en(F)$.
When $\en(F)\le\mu d/10^5$, each vertex has a neighbour $w$ with
$|F_w-(RF)_w|\le4\en(F)/d$. By~\eqref{eq:smooth} each $(RF)_v$
is within $1/10$ of a bit, and adjacent vertices choose the same bit.
Connectivity gives a common bit $\zeta$. Each vertex differing from
$\zeta$ contributes at least $9/10$ to the last sum, so there are
at most $5 \en(F)$ of them and $\norm{RF-\zeta}_\infty\le 5\en(F)/d$.
For larger cuts~\eqref{eq:constant} holds with either bit.
\end{proof}

\subsection{Sampling the edges}\label{sub:sampling}

Fix all widths and requests of Lemma~\ref{lem:layer}. Let $N$ be a
sufficiently large even integer with all widths multiples of $1/N$.
We choose $\mu$ sufficiently small, then $\gamma$ sufficiently small,
then $d$ sufficiently large, in particular $d\ge\mu^{-2}$. Put
\[
                  \err=\mu+\gamma/\mu+d^{-1/40}.
\]
Constants in $O_N$ may depend on all parameters fixed before $\mu$.
Thus each of finitely many errors $O_N(\err)$ can be made smaller
than any prescribed positive constant fixed before $\mu$.
We keep the matrices $R,P$ of Lemma~\ref{lem:smooth} throughout.

We shall approximate both the size and the signed sum of every
cut of a weighted graph by sampling its edges. The last sampling step
will be left open in \layerprop{e} until we know which walks to avoid.

Let $s$ be a sufficiently large integer and
$54/(\mu d)\le\tau\le1$. Give the edges of $H$ symmetric weights
$0\le W_e\le s^{-32}$. Orient the edges arbitrarily and let $B$ be
the set of ends of edges of positive weight. Write $J/s$ for the
adjacency matrix of $J$ divided by $s$. We shall approximate $W$
by $Y=J_s/s$, where $J_s$ is a spanning subgraph of $H$ using only
edges of positive weight. In the next lemma $\psi$ ranges over the
two functions $x\mapsto |x|$ and $x\mapsto x$.
In the \emph{last round} on a graph $J_{s^{32}}$ we retain each
edge independently with probability $s/s^{32}$. For its cut test
each edge has weight $s^{-32}$, and its coefficient is the retention
indicator divided by $s$, minus $s^{-32}$.

\Needspace{9\baselineskip}
\begin{lemma}[Sampling]\label{lem:sample}
There exists $J_s$ such that for both functions $\psi$ and all cuts $F$,
\begin{equation}\label{eq:sample}
 \abs{\sum_e(Y_e-W_e)\psi(\Delta_e F)}
   \le C s^{-1/4}\left(\en_W(F)+\tau \en(F)
             +\sum_{v\in B}(F_v-(RF)_v)^2\right)
\end{equation}
where $C$ is absolute. We can choose $J_{s^{32}}$ satisfying this
bound at scale $s^{32}$ so that any last round avoiding the bad
events of Lemma~\ref{lem:select} gives such a $J_s$.
\end{lemma}

\begin{proof}
Consider the scales $s,s^{32},s^{32^2},\ldots$. Stop at the first
$r>s$ for which $W_e\ge r^{-32}$ on all edges of positive weight.
Process these scales in decreasing order, starting with weights $W_e$.
At scale $r$, keep a current weight $w_e\ge1/r$ unchanged. For
$0<w_e<1/r$ replace $w_e$ independently by $1/r$ with probability
$rw_e$ and by zero otherwise. Thus every positive weight is at least
$r^{-32}$ before this round and at least $1/r$ afterwards.

Use~\eqref{eq:cost} on the random edges of the round, with weights
$w_e$ and coefficients the new weights minus $w_e$. The required
inequality on $\Delta_e Rf$ follows from Lemma~\ref{lem:smooth}.
Resampling the input at a nonzero coordinate changes a test by at
most $1/r$, with expected absolute change at most $2w_e$.
For a given irreducible vector $u$ the expectations sum to at most
$2\sum_e w_e u_e^2\le2Q(u)$. Thus Lemma~\ref{lem:select} applies.
In~\eqref{eq:cuttest} extend the first sum on the right to all
current edges and the last to the original endpoint set $B$.

For a fixed cut add $\tau\en(F)+\sum_{v\in B}(F_v-(RF)_v)^2$ to
its current weight. By~\eqref{eq:cuttest} the resulting quantity
increases by a factor of at most $1+O(r^{-1/4})$ in each round.
Since $\sum_r r^{-1/4}=O(s^{-1/4})$, the product of these factors
is bounded. Summing the errors for either function gives~\eqref{eq:sample}.

As $W_e\le s^{-32}$ initially, all positive weights just after
scale $s^{32}$ are equal to $s^{-32}$. Their edges form a graph
$J_{s^{32}}$ satisfying~\eqref{eq:sample} at that scale by the same
argument. The step at scale $s$ is precisely the last round
defined above.
\end{proof}

For the singleton cut $F=\ind_v$ we have
$\norm{F-RF}^2=1+1/d$. Thus if $d_W(v)=O(1)$, the estimate gives
$d_{J_s}(v)/s=d_W(v)+O(s^{-1/4})$. We shall use restrictions of
$P$ divided by fixed positive numbers. Since $P_e\le1/d+\mu$,
we may choose $\mu$ and $d$ to meet the required weight bounds.
We fix $\tau$ in each application before increasing $d$.

Apply Lemma~\ref{lem:sample} with $W=P$, $\tau=1$ and $s=t$.
Since $\sum_v(F_v-(RF)_v)^2\le4\en(F)$, the resulting graph $J_0$
has bounded maximum degree and
$\en_{J_0}(F)=(1\pm O(t^{-1/4}))t\en(F)$ on all cuts. In particular,
$J_0$ is connected. We use it only to group nearby vertices.

\section{Choosing the vertex classes}\label{sec:groups}

We now choose the classes of Section~\ref{sec:layer}. Two
requirements pull in different directions. We need exact class sizes
to obtain perfect matchings, and enough independence to estimate
cuts in the resulting layers. We partition nearby vertices into small
groups and assign a fixed number in each group to each class at random.
We compare cuts in different layers by averaging over walks of length three.

\localhead{Marking edges}
For the packing graphs in \layerprop{c} we want edges lying in
many small dense subgraphs. Choose a set
attaining the minimum in~\eqref{eq:M} and let $\mathcal Y$ be the
family of its distinct images under automorphisms of $G$. Each vertex
lies in the same number $r_0$ of members of $\mathcal Y$. Mark an edge
if both its ends occur together in at least
$\eps r_0/2$ images. The resulting invariant graph $G'$ has degree
$\theta d$ for some $\theta\ge\eps$. Indeed, averaging the internal degree of
a vertex over the images containing it gives at least $2\eps d$,
by transitivity and double counting. The discarded edges contribute
at most $\eps d/2$ to this average. We use the same notation $G'$
for its lift in the double cover.

\subsection{Grouping vertices and choosing lifts}

Recall the connected graph $J_0$ of Section~\ref{sub:sampling}.
On either side of $H$, form an auxiliary graph by joining vertices
with a common neighbour in $J_0$. It has bounded maximum degree and
is connected, since an even path in $J_0$ gives a walk in this graph.

Root a spanning tree of the auxiliary graph and work upwards.
At each vertex collect it together with the remainders from its
children. If the number collected is $j$ modulo $N$, $0\le j<N$,
pass to the parent a connected set of $j$ vertices containing the
current vertex if $j>0$, and nothing if $j=0$. Partition the rest
arbitrarily into groups of $N$. The collected set is connected and
has $O_N(1)$ vertices, so members of each group are at bounded
distance in $J_0$. Set aside the remainder at the root.

For $H=G$ do this on both sides. In the double cover do it only
on the positive side and reflect the groups to the other side by
interchanging the two lifts of each vertex. Set aside every group
meeting a lift of $X_0\cup S_0$, together with its reflection in the
double cover. For $H=G$ set aside further groups on the side with
more groups until the two counts agree. Call the remaining groups
\emph{full} and the vertices outside them \emph{exceptional}. The
set $\Fz$ of exceptional vertices meets both sides equally. Since we
set aside $O(|X_0|+|S_0|)$ groups in addition to the remainders,
\begin{equation}\label{eq:exception}
  k_0=|\Fz|=O_N(\gamma d+1),\qquad k_0/(\mu d)=O_N(\err).
\end{equation}
Since $|V(G)|\ge d+1$, full groups still contain a positive proportion
of each side.

\localhead{Frozen vertices}
For each original vertex outside $X_0$ with a lift in $\Fz$, retain
exactly one lift. These retained exceptional vertices form the frozen
set. For $H=G$,
\eqref{eq:frozen} follows from~\eqref{eq:balance} since the remaining
full groups balance. In the double cover assign opposite lifts to
the two ends of every edge of $M_0$, except that the distinguished
extra edge, when present, receives two positive lifts. The number of unmatched frozen vertices has the parity
of $|V(G)\setminus X_0|$, since each reflected pair of full groups
accounts for $N$ original vertices. If this number is even, divide
the unmatched vertices equally between the sides. Otherwise assign
one more to the negative side. Its contribution $-2$ cancels the
contribution $2$ of the distinguished edge in~\eqref{eq:frozen}.

\localhead{Classes in the full groups}
For $H=G$ take an independent uniform permutation of $N$ labels in
each full group, reserving exactly $pN$ labels for each class of
width $p$ on its side. In the double cover take an independent
permutation for each reflected pair of groups and assign the labels
to the $N$ original vertices.
Half the labels choose positive lifts and half negative lifts, with
the same quotas $pN$ for each class. This keeps exactly one lift of
each original vertex. Thus if there are $m$ full groups on each
side, each class of width $p$ has exactly $mpN$ vertices.

For every $v\notin\Fz$ the probability of belonging to a layer of
width $p$ is $p$. For $vw\in E(H)$ with $v,w\notin\Fz$, the probability
that $v,w$ lie in given layers of widths $p,q$, respectively, is
$pq$ if they use different permutations and $pqN/(N-1)$ otherwise.
In the dependent case the two ends correspond to distinct original
vertices and require labels of opposite signs.

Fix one representative per group on each side and write $\pi(v)$ for
the representative of $v$, putting $\pi(v)=v$ on $\Fz$. For every cut,
\begin{equation}\label{eq:group}
                 \sum_v |F_v-F_{\pi(v)}|\le O_N(1) \en(F).
\end{equation}
Indeed, join group members to their representatives by paths of
bounded length in $J_0$. Since $J_0$ has bounded degree, each edge is
used $O_N(1)$ times. Each separated pair uses a cut edge, and
$\en_{J_0}(F)=O_N(\en(F))$. In the double cover take reflected paths
on the negative side and apply the same bound to the reflected cut.
Reflection preserves $\en$ by invariance of $P$.

\subsection{The three-step estimate}

To compare a cut near $v$ and $w$, take neighbours $a$ of $v$
and $b$ of $w$ in a layer $U$. In the sequence $a,v,w,b$ the same
permutation may decide whether $a\in U$ and which class contains $w$.
We use colours to separate these choices (cf.~\cite{Buc}).

\localhead{Colours and degrees}
Put $r=\lceil d^{1/10}\rceil$
and use colours from $[r^2]$. Groups sharing a permutation receive
the same colour. Colour the vertices of $\Fz$ individually.
We can fix a colouring $\kappa$ such that every vertex sends $R$-weight
at most $2/r^2$ to each colour. We will require the permutations
to satisfy, for every vertex $v$ and every requested layer $U$ of width $p$,
\begin{equation}\label{eq:degrees}
 \begin{aligned}
 R(v,U)&=p+O_N(\err),& P(v,U)&=p+O_N(\err),\\
 (P|_{G'})(v,U)&=\theta p+O_N(\err),& P(v,\Fz)&\le k_0/d+\mu .
 \end{aligned}
\end{equation}
Here $P|_{G'}$ is obtained by setting the entries off the marked
edges to zero. For the colouring, take independent uniform colours,
one per permutation and one per exceptional vertex. For the degree
estimates test $R$ and its restriction to $G'$. The respective means
are within $k_0/d$ of $p$ and $\theta p$ by the single-vertex probabilities.
Passing from $R$ to $P$ changes either sum by at most $\mu$.
One input controls at most $2N$ vertices, so changing it affects
a sum by $O_N(1/d)$. At most $d$ inputs occur in that sum. By~\eqref{eq:tail} the failure
probability for deviation $1/r^2$ is at most $2\exp(-c_N d/r^4)$ for
some $c_N>0$. The numbers of inputs per event and of events per input
are polynomial in $d$. Thus~\eqref{eq:lll} fixes the colours. For the permutations include the degree events with
the tests below, with weight twice their probability. Their input sets
have size $O_N(d)$, so $(1-r^{-320})^{O_N(d)}\ge1/2$ for large $d$.
Their total weight per input is less than $r^{-640}$.

\localhead{Averages over a layer}
Fix a layer $U$ of width $p$ and a cut $F$ of $H$. At $v$ we average $F$ over
neighbours in $U$ of colour different from $\kappa(v)$. Put
\[
 R'_{va}=R_{va}\ind_{\kappa(v)\ne\kappa(a)},\qquad
 s_v=R'(v,U),\qquad y_v=\frac{1}{s_v}\sum_{a\in U}R'_{va}F_a .
\]
Set $y_v=0$ if $s_v=0$. Under~\eqref{eq:degrees} we have
$s_v=p+O_N(\err)\ge p/2$. Write
$K_{vw}=y_v(1-y_w)+y_w(1-y_v)$ for the probability that independent
bits with means $y_v,y_w$ differ.

For the middle step let $J$ be the restriction of $P$ to a fixed
set of ordered edges, or put $J_{vw}=\ind_{w=\pi(v)}$. Each row
sum is at most one and each column sum at most $N$.
For each ordered pair $v,w$ take a function $\xi_{vw}$ with values
in $[-1,1]$ depending only on the permutations of the groups containing
$v,w$. A vertex in $\Fz$ contributes no random input. Expectations
refer to the original independent permutations. The list of triples
$(U,J,\xi)$ in the next lemma is chosen before the permutations.
Its size is bounded independently of $d$.

\Needspace{8\baselineskip}
\begin{lemma}[Three-step estimate]\label{lem:three}
We can choose the permutations so that~\eqref{eq:degrees} holds
and, for every listed triple $(U,J,\xi)$ and every cut $F$,
\begin{equation}\label{eq:three}
 \abs{\sum_{v,w}J_{vw}(\xi_{vw}-\E\xi_{vw})y_v(1-y_w)}
                          \le O_N(\err) \en(F).
\end{equation}
The same holds with $y_v(1-y_w)$ replaced by $y_v-y_w$ or by $K_{vw}$.
\end{lemma}

\begin{proof}
We first prove the bound with the denominators in the averages
cleared, replacing $y_v(1-y_w)$ by
\[
  s_vs_w y_v(1-y_w)=\sum_{a,b\in U} R'_{va}R'_{wb} F_a(1-F_b).
\]
Thus the indices of a term are the successive vertices $a,v,w,b$,
where the middle step may go from $v$ to its representative.

\localhead{Separating the random choices}
First take the quadruples with
$\{\kappa(a),\kappa(b)\}\cap\{\kappa(v),\kappa(w)\}=\varnothing$.
For each ordered pair of endpoint colours form one test. Its coordinates
are all such quadruples $i=(a,v,w,b)$ of these endpoint colours with
$R_{av}J_{vw}R_{wb}>0$, whether or not $a,b$ belong to $U$. The
ordered pair for coordinate $i$ is $(a,b)$. Put
\[
 w_i=r^3 R_{av}J_{vw}R_{wb},\qquad
 c_i=w_i\ind_{\{a,b\in U\}}\big(\xi_{vw}-\E\xi_{vw}\big),\qquad
 \tau=r^{-2}.
\]
Only $c_i$ is random. Since $P\ge R/2$, each weight satisfies
$r^{-32}\le r^3/(2d^3)\le w_i\le r^3/d^2\le1$.
The ends are at distance $O_N(1)$ in $H$. By Cauchy--Schwarz
along a path and~\eqref{eq:smooth},
$(\Delta_i Rf)^2\le O_N(1/(\mu d))\en(f)\le r^{-2}\en(f)$
for large $d$. Each coordinate reads at most four permutations. Each
permutation occurs in $O_N(d^3)\le r^{32}$ coordinates over all
tests, since $r^{32}\ge d^{3.2}$.

For each test reveal the permutations of its endpoint colours.
This determines all indicators of membership of $a,b$ in $U$.
The permutations at $v,w$ are still unrevealed. Thus for any
irreducible $u$ the conditional mean of $\sum_i c_i\psi(u_i)$ is
zero. A given permutation controls at most $2N$ middle vertices.
For each of the two prescribed endpoint colours the corresponding
outer step has total $R$-weight at most $2/r^2$. The total weight
of coordinates using a given middle permutation is therefore
\[
                   O_N\big(r^3(2/r^2)^2\big)=O_N(1/r),
\]
using the bounds on the row and column sums of $J$.
Twice this weight bounds the change on resampling the permutation.
Counting just the nonzero coordinates and adding over the middle
permutations gives an upper bound $4\sum_i w_i u_i^2\le4Q(u)$.
We can therefore apply Lemma~\ref{lem:select} with the degree events
from~\eqref{eq:degrees}.

\localhead{Adding the tests}
In~\eqref{eq:cuttest} we have $\psi(F_a-F_b)=F_a(1-F_b)$.
Divide by $r^3$ and add over at most $r^4$ pairs of colours.
For the first term on the right we use
\begin{equation}\label{eq:along}
    \sum_{a,v,w,b}R_{av}J_{vw}R_{wb}|F_a-F_b|=O_N(\en(F)).
\end{equation}
Indeed, split $|F_a-F_b|$ along $a,v,w,b$. The two outer steps
contribute at most $2(1+N)\en_R(F)$ by the row and column bounds
on $J$. The middle step contributes at most $2\en(F)$ for a
restriction of $P$, and is covered by~\eqref{eq:group} otherwise. Each vertex occurs in at most $2r^2$ endpoint sets for this triple,
since it fixes one of the two colours. As
$\sum_v(F_v-(RF)_v)^2\le4\en(F)$, the endpoint and $\tau$ terms
after division by $r^3$ are together
$O((r^2+r^4\tau)/r^3)\en(F)=O(\en(F)/r)$.
Now $r^{-1/4}\le d^{-1/40}\le\err$, giving the required error.

\localhead{Restoring the omitted terms}
It remains to restore terms with $\kappa(a)=\kappa(w)$ or
$\kappa(b)=\kappa(v)$. There are none to restore for representative
edges, whose ends have the same colour. For a real middle edge
consider the first equality. Bound $F_a(1-F_b)$ by
$|F_a-F_v|+|F_v-F_w|+|F_w-F_b|$. For the first difference, fixing
$a,v$ leaves total weight at most $2/r^2+\mu$ from $v$ to possible
$w$. For the other two, fixing $v,w$ leaves total weight at most
$2/r^2$ from $v$ to possible $a$. The cost is $O_N(\err)\en(F)$.
The other equality is symmetric.

Finally~\eqref{eq:along} gives
$\sum_{v,w}J_{vw}s_vs_w y_v(1-y_w)=O_N(\en(F))$.
Since $s_vs_w=p^2(1+O_N(\err))$ and $|\xi_{vw}-\E\xi_{vw}|\le2$,
replacing $s_vs_w$ by $p^2$ in the centred sum costs
$O_N(\err)\en(F)$. Dividing by $p^2$ proves~\eqref{eq:three}.
Apply the same estimate to $1-F$ and add or subtract to obtain
the last two versions.
\end{proof}

\section{Extending a cut and applying Hall's theorem}\label{sec:extend}

Fix a layer $U$ of width $p$. The set in Hall's condition lies
in $U$, whereas the walks in \layerprop{d} lie outside $U$.
We extend a cut of $U$ to $H$ so that its size in $U$ controls
both the degree errors in $U$ and the number of these walks whose
ends are separated. The extension will depend only on the cut,
so the same estimates will apply to every later choice of walks.

\subsection{Extending cuts from a layer}

For a cut $F$ of $H$, use the averages
$y_v$ and the disagreement probabilities $K_{vw}$ from
Lemma~\ref{lem:three}. Write $D=\sum_{v,w}P_{vw}K_{vw}$.
Let $B,C$ be requested layers of widths $b,c$ respectively.
Here and below we also allow $V=V(H)$ as a layer of width one.

Apply Lemma~\ref{lem:three} with $J=P$ and
$\xi_{vw}=\ind_B(v)\ind_C(w)$. In fixing the permutations we include
every such choice and the two further choices in the proof below.
The joint probabilities from Section~\ref{sec:groups} yield
\begin{align}
 \sum_{v\in B,w\in C}P_{vw}K_{vw}
   &\le \frac N{N-1}bcD+O_N(\err)\en(F),\label{eq:upper}\\
 \sum_{v,w\in U}P_{vw}K_{vw}
   &\ge p^2D-O_N(\err)\en(F).\label{eq:lower}
\end{align}
Indeed, away from $\Fz$ the joint probability lies between $bc$
and $bcN/(N-1)$. The upper bound still holds for edges meeting
$\Fz$, even when one layer is $V$. For the lower bound with
$B=C=U$ we may lose the contribution of such edges. Their total
directed weight is at most $2k_0$. Taking $\zeta$ from
Lemma~\ref{lem:smooth} and using $s_v\ge p/2$, we have
\begin{equation}\label{eq:yconstant}
 |y_v-\zeta|\le 2|(RF)_v-\zeta|/p=O_N\big(\en(F)/(\mu d)\big).
\end{equation}
Since $K_{vw}\le |y_v-\zeta|+|y_w-\zeta|$, their contribution fits the
error in~\eqref{eq:lower} by~\eqref{eq:exception}.

\localhead{The extension}
Fix a cut $x$ of $U$ and put $W=P[U]/p$, $e=\en_W(x)$ and
$\chi=\ind_U$. Recall that $P[U]$ vanishes off $U\times U$, so
$e$ is independent of the values outside $U$. The same holds for
$y_v$, even when $v\notin U$. Round $y_v$ to the nearer bit, rounding
ties up. Denote this bit by $f_v$ and set
\[
 F_v=\begin{cases}x_v& v\in U,\\ f_v& v\notin U.\end{cases}
\]
Write $r_v=|F_v-(RF)_v|$, and take $\zeta$ for this $F$ as in
Lemma~\ref{lem:smooth}. We use $\sigma_v=1$ on $V^+$ and $-1$ on
$V^-$ as before. In the next lemma each of $B,C$ is either equal to
$U$, disjoint from $U$, or all of $V$.

\Needspace{13\baselineskip}
\begin{lemma}[Cut extension]\label{lem:extend}
For every cut $x$ of $U$, its extension $F$ satisfies
\begin{align}
       \sum_{v\in B,w\in C}P_{vw}|F_v-F_w|
                   &\le O(bc)e/p,\label{eq:cross}\\
  \abs{\sum_{v\in U}\sigma_v(1-d_W(v))x_v}
                   &\le \big(O(1/N)+O_N(\err)\big)e .\label{eq:signed}
\end{align}
In particular $\en(F)=O(e/p)$ and $\sum_{v\in B}r_v=O(b)e/p$.
On the exceptional set $\Fz$ we have
\begin{equation}\label{eq:frozencut}
 \sum_{v\in\Fz}\left(|F_v-\zeta|+\sum_w P_{vw}|F_v-F_w|\right)
                       \le O_N(\err)e/p .
\end{equation}
\end{lemma}

\begin{proof}
We prove the three bounds in order.

\localhead{Crossing edges}
Since $s_v\ge p/2$ and $R\le2P$,
\[
 \sum_{v\in U}|x_v-y_v|
 \le \frac4p\sum_{v,w\in U}P_{vw}|x_v-x_w|=8e .
\]
Rounding therefore gives $\sum_{v\in U}|x_v-f_v|\le16e$.
Two independent bits with means $y_v,y_w$ disagree with probability
$K_{vw}$. If $f_v\ne f_w$, this probability is at least $1/2$.
Comparing the two bits also with $F_v,F_w$ gives
\[
 |f_v-f_w|\le2K_{vw},\qquad
 K_{vw}\le |F_v-y_v|+|F_v-F_w|+|F_w-y_w|.
\]
Summing the second inequality over $U$ with weights $P_{vw}$ gives
at most $4p\cdot8e+2pe=34pe$, by~\eqref{eq:degrees}.
Now~\eqref{eq:lower} yields $D\le34e/p+O_N(\err)\en(F)$.
By~\eqref{eq:upper} we obtain~\eqref{eq:cross} for $f$ with an
extra error $O_N(\err)\en(F)$. Restoring $x$ on $U$ at the first
end costs at most $2c\cdot16e$ by~\eqref{eq:degrees} if $B$ meets
$U$, in which case $b\ge p$. Thus the cost is $O(bc)e/p$.
The second end is similar. We have shown
\[
 \sum_{v\in B,w\in C}P_{vw}|F_v-F_w|
       \le O(bc)e/p+O_N(\err)\en(F).
\]
For $B=C=V$ the left side is $2\en(F)$. Absorbing the last term
gives $\en(F)=O(e/p)$ and then $D\le35e/p$. Substituting back gives
\eqref{eq:cross} with an absolute constant, since $\err$ can be
made small after the widths have been fixed. Taking $C=V$ and using
$R\le2P$ gives the assertion on $r_v$.

\localhead{The signed degree error}
The sum in~\eqref{eq:signed} is the difference of two sums, with
coefficients $\sigma_v\chi_v$ and $\sigma_vd_W(v)$ on all of $V$.
We first use $y_v$ in place of $F_v$ in both. The two sums will
have the same main term $p\sum_v\sigma_v y_v$.

Each full group lies on one side and contains exactly $pN$ vertices
of $U$. Thus on each such group $\sum_v\sigma_v(\chi_v-p)=0$.
Subtract $y_{\pi(v)}$ in that group and use Lemma~\ref{lem:three}
with the representative matrix and $\xi_{v,\pi(v)}=\sigma_v\chi_v$
to obtain
\begin{align*}
 \sum_v\sigma_v(\chi_v-p)y_v
 &=\sum_{v\notin\Fz}\sigma_v(\chi_v-p)(y_v-y_{\pi(v)})
                   -p\sum_{v\in\Fz}\sigma_v(y_v-\zeta)\\
 &=O_N(\err) \en(F).
\end{align*}
For $v\notin\Fz$ we used $\E\chi_v=p$. For the exceptional sum
we used $|\Fz\cap V^+|=|\Fz\cap V^-|$ and~\eqref{eq:yconstant}.
Orient the edges from the positive to the negative side. Another
application of Lemma~\ref{lem:three}, with $\xi_{vw}=\chi_v\chi_w$,
gives
\begin{align*}
 \sum_v\sigma_v d_W(v)y_v
   &=p^{-1}\sum_{v\in V^+,\,w\in V^-}
                P_{vw}\chi_v\chi_w(y_v-y_w)\\
   &=p\sum_v\sigma_v y_v+O\big(pD/(N-1)\big)+O_N(\err)\en(F).
\end{align*}
In fact, on edges avoiding $\Fz$ we have
$\E(\chi_v\chi_w)=p^2$ up to an error at most $p^2/(N-1)$.
The main term follows from the row and column sums of $P$, and the
error from $|y_v-y_w|\le K_{vw}$. Edges meeting $\Fz$ are handled
as in~\eqref{eq:lower}.

Now subtract the two estimates. Replacing $y$ by $F$ in the
difference costs $O_N(\err)e$, since $\chi-d_W$ vanishes off $U$,
$\norm{\chi-d_W}_\infty=O_N(\err)$ by~\eqref{eq:degrees} and
$\sum_{v\in U}|x_v-y_v|\le8e$. As $pD\le35e$, this gives~\eqref{eq:signed}.

\localhead{Exceptional vertices}
Put $h_*=\norm{RF-\zeta}_\infty$. On $\Fz$,
$|F_v-\zeta|\le2|y_v-\zeta|\le4h_*/p$. Since
$R|F-\zeta|=|RF-\zeta|$ and $|F-\zeta|\le |F-RF|+h_*$ coordinatewise,
we have
\[
       \big(P\,|F-\zeta|\big)_v\le h_*+\mu\big(\Omega\,|F-RF|\big)_v .
\]
Here $|F-\zeta|$ denotes the vector of absolute values. Using
$|F_v-F_w|\le|F_v-\zeta|+|F_w-\zeta|$ and $\sum_v r_v\le4\en(F)$,
we see that the left side of~\eqref{eq:frozencut} is at most
$(1+8/p)k_0h_*+4\mu \en(F)$, which gives the result by
\eqref{eq:constant} and~\eqref{eq:exception}.
\end{proof}

\subsection{Supports and the matching condition}\label{sub:supports}

\localhead{Hall's condition inside a layer}
In each remaining application of Lemma~\ref{lem:sample}, take
$\tau$ equal to the smallest positive width requested. For each
layer $U$ of width $p$ apply it to $W=P[U]/p$ at scale $t$ and
restrict the sampled graph to $U$. Call the result $J$. This will
be the support in \layerprop{a}.
For any cut $x$ of $U$ use its extension $F$ above.
By Lemma~\ref{lem:extend}, the two tests in~\eqref{eq:sample} give
\begin{equation}\label{eq:both}
 \en_{J/t}(x)=(1\pm O(t^{-1/4}))e,\qquad
 \abs{\sum_{vw}(J_{vw}/t-W_{vw})(x_v-x_w)}\le O(t^{-1/4})e ,
\end{equation}
where $vw$ ranges over edges of $H[U]$ from $V^+$ to $V^-$.
Indeed, $\tau \en(F)+\sum_{v\in U}r_v^2=O(e)$.

Call a cut $x$ \emph{increasing} if $x_v\le x_w$ on every edge
$vw$ of $J$ directed from $U^+$ to $U^-$. Suppose $x$ is increasing.
The signed sum for $J/t$ then equals $-\en_{J/t}(x)$, since all
crossing edges contribute negatively. The corresponding sum for $W$
is $\sum_v \sigma_v d_W(v)F_v$. Thus~\eqref{eq:signed} and
\eqref{eq:both} give
\begin{equation}\label{eq:hall}
 \sum_{v\in U}\sigma_v x_v
 \le -\en_{J/t}(x)+\big(O(t^{-1/4}+1/N)+O_N(\err)\big)e
 \le -e/2 .
\end{equation}
For $S\subseteq U^+$ take $x=\ind_{S\cup N_J(S)}$. The left side
is $|S|-|N_J(S)|$. The cut is increasing, so
$|N_J(S)|-|S|\ge e/2$. Hall's theorem gives a perfect matching
since $|U^+|=|U^-|$. A cut with no edges of $J$ has $e=0$,
hence $\en(F)=0$ by~\eqref{eq:cross}.
Since $P\ge R/2$ and $H$ is connected, the cut
is trivial. The maximum degree is at most $2t$ by singleton cuts
and~\eqref{eq:degrees}. The cut bound in \layerprop{a} will follow in the
next section.

\localhead{Charging walks to supports}
The margin $e/2$ in~\eqref{eq:hall} will allow us to add vertices to
the matching. For this purpose, say that a weighted graph has
\emph{cost at most $h$ for $U$} if its cut weight at $F$ is at most
$he/p$ for every cut $x$ of $U$ and its extension $F$.
For example, let $J$ be an unweighted support of cost at most $h$.
If a family of walks in $J$ uses each edge at most $m$ times, then
at most $mhe/p$ walks have ends on different sides of $F$. Each
such walk uses a crossing edge.

Let $B,C$ have widths $b,c$ as in~\eqref{eq:cross}. Restrict
$P$ to any set of edges between them (inside $B$ if $B=C$)
and divide by a fixed $\lambda>0$. Apply Lemma~\ref{lem:sample} at scale $s$.
By~\eqref{eq:cross} and $r_v^2\le r_v$, the sampled graph divided by
$s$ has cost at most
\begin{equation}\label{eq:charge}
                 O\big(bc/\lambda+s^{-1/4}(b+c)\big).
\end{equation}
We can include the frozen vertices on one side. By~\eqref{eq:frozencut}
and $R\le2P$ this adds an error $O_N(\err)$, which can be absorbed
in the positive bound~\eqref{eq:charge}.

\localhead{Packing graphs}
For \layerprop{c}, consider a layer of width $b$. Recall that the marked graph
$G'$ has degree $\theta d$, with $\theta\ge\eps$. To obtain $\Gamma$, sample
the restriction of $P$ to the marked edges in the layer, divided by
$\theta b$, at scale $D_0$. Its degrees are $(1\pm .01)D_0$ by
\eqref{eq:degrees} and the singleton tests.

Suppose $R_0$ is a set of vertices of $\Gamma$ such that $\Gamma[R_0]$
contains no nonempty subgraph of order at most $m_*$ and minimum degree
at least $q_0$. Let $S\subseteq R_0$. For each $Y\in\mathcal Y$ let
$S_Y$ be the vertices of $S$ projecting into $Y$. Since only one lift
of each vertex was retained, $|S_Y|\le m_*$. Successively removing
vertices of degree less than $q_0$ gives $e_\Gamma(S_Y)\le q_0|S_Y|$.
In the sum over $Y$, each vertex occurs $r_0$ times and each edge at
least $\eps r_0/2$ times. Hence
\[
           2e_\Gamma(S)\le 4q_0 |S|/\eps\le .004D_0 |S|.
\]
Counting edges leaving $S$ and using the degree bounds gives
$|S|\le2|N_\Gamma(S)\setminus S|$.

\localhead{Between layers}
For \layerprop{b}, sample all edges between the outside layer of width $b\le p$
and $U$ with weights $P/p$ at scale $t$, adding the frozen vertices
to the outside if requested. The degrees divided by $t$ are
$1+O(t^{-1/4})+O_N(\err)$ outside and
$b/p+O(t^{-1/4})+O_N(\err)$ inside by~\eqref{eq:degrees} and
the singleton tests. The extra term from frozen neighbours is bounded
using $P(v,\Fz)\le k_0/d+\mu$. Both degrees are at most $2t$.
When $p=60b$, the minimum outside degree is at least fifty times
the maximum inside degree for large $t$. Double counting gives (b).

Equation~\eqref{eq:charge} gives costs $O(tb)$ and $O(D_0 b/\theta)$
respectively for the unweighted supports (a) and (c) outside $U$,
and $O(t\max\{b,c\})$ for a support between outside layers.
Thus each outside support $J$ costs at most $C_0p_J$ for a constant
$C_0=O(t+D_0/\eps)$ independent of the widths and of the number of
requests. For the support from the outside layer to $U$, give each
edge weight $4/t$. The weighted degree at each outside vertex is
at least one and the cost is $O(b+t^{-1/4}p)$.

\localhead{Adding the outside vertices}
To prove \layerprop{d}, take an increasing cut of the graph of
allowed edges on $U\cup E$, where $E$ is the set of copies.
Write $x$ for its restriction to $U$ and $F$ for the extension
of $x$ to $H$. By~\eqref{eq:hall} it suffices to bound the signed
sum of the bits on the copies by $e/2$, counting positive copies
with sign $+1$ and negative copies with sign $-1$.

First give each copy the value of $F$ at its original. A pair of
nonfrozen copies contributes zero unless the walk between the
originals crosses the cut. Counting crossing steps in each support
$J$ with multiplicity at most $m_J$ gives an upper bound
$(e/p)C_0\sum_J m_Jp_J$. For frozen copies, subtract $\zeta$ from
each value. Their two sides have equal size, so the sum is unchanged
and~\eqref{eq:frozencut} bounds it by $O_N(\err)e/p$.
Now restore the assigned bits on the copies. If a copy increases
the signed sum, a positive copy changes from zero to one or a negative
copy from one to zero. In either case every neighbour in $U$ has
the new bit, since the prescribed cut is increasing. Thus each edge from the original vertex to these neighbours
crosses $F$. Their total weight is at least one. Since there are at
most two copies per vertex, the total increase is at most twice
the crossing weight of the support with edge weights $4/t$.

In total, the signed sum outside $U$ is bounded by $e/p$ times
\[
   C_0\sum_J m_Jp_J+O_N(\err)+O(b+t^{-1/4}p)<p/2 .
\]
Indeed choose $t$ large, then $\beta$ small in terms of $C_0$ and
the absolute constants, and finally make $O_N(\err)$ sufficiently
small after fixing the widths. Now use~\eqref{eq:budget}.
Together with~\eqref{eq:hall} this makes the total signed sum
nonpositive. Take any subset of the positive side of $U\cup E$ and
give it and its neighbourhood bit one, and every other vertex bit
zero. This cut is increasing, so Hall's condition holds. The two
sides have equal size by the pairing and the balance of the frozen
copies, proving \layerprop{d}.

\section{Small sets and the choice of the last matchings}\label{sec:short}

We finish the proof of Lemma~\ref{lem:layer}. A bound on the number
of edges induced by a small set will serve two purposes. It will
give the lower bound on cut sizes in \layerprop{a} and allow us
to count forbidden walks through a given edge in \layerprop{e}.

\subsection{Small sets}

For any $Y\subseteq V(H)$ with $|Y|<m_*$ we have
\[
                  \sum_{v,w\in Y}P_{vw}\le(4\eps+\mu)|Y|.
\]
Indeed, the projection of $Y$ spans at most $\eps d|Y|$ edges
by~\eqref{eq:M}. Each has at most two lifts, and each lift is counted
twice in the sum for $R$. The remaining term follows from the row
sums of $\Omega$.

Fix a requested layer $U$ of width $p$ and put $W=P[U]/p$ as in
Section~\ref{sub:supports}. Let $S\subseteq U$ with
$0<s=|S|\le\exp(g/2)$. In~\eqref{eq:lower} take $F=\ind_S$ on the
whole graph, so $\en(F)\le s$. Here
$y_v=R'(v,S)/s_v$. Since $s_v=p+O_N(\err)$ and
$R'(v,V(H))=1+O(r^{-2})$ for the colour parameter $r$ of
Section~\ref{sec:groups}, symmetry gives
\[
      \sum_v y_v=(1/p+O_N(\err))s,\qquad
      \sum_{v\in U}y_v=(1+O_N(\err))s .
\]
Expand $K_{vw}=y_v+y_w-2y_vy_w$ in~\eqref{eq:lower}.
By~\eqref{eq:degrees}, summing $y_v+y_w$ with weights $P_{vw}$
over $U\times U$ gives $2ps+O_N(\err)s$. The sum with weights
$p^2P_{vw}$ over $V\times V$ has the same estimate. Therefore
\begin{equation}\label{eq:product}
 \sum_{v,w\in U}P_{vw}y_vy_w
   \le p^2\sum_{v,w}P_{vw}y_vy_w+O_N(\err)s=O(ps/T).
\end{equation}
For the last bound the set where $y_v\ge1/T$ has size at most
$2Ts/p<m_*$, since $m_*=\exp(25g)$ and the widths are fixed. The directed
weight within this set is at most $(4\eps+\mu)2Ts/p$. The other
terms of the full sum contribute at most $(2/T)\sum_v y_v$.
Recall that $\eps\le T^{-4}$.

By~\eqref{eq:product}, the ordered edges $vw$ in $S$ with
$\min\{y_v,y_w\}\ge T^{-1/4}$ have total $P$-weight $O(ps/\sqrt T)$.
For each $v\in S$ with $y_v<T^{-1/4}$, the colour bound gives
\[
 P(v,S)\le R'(v,S)+2/r^2+\mu
         =s_vy_v+2/r^2+\mu\le 2pT^{-1/4}+2/r^2+\mu .
\]
Every remaining edge has such an end. As $2/r^2+\mu\le pT^{-1/4}$
for our choice of parameters, the average weighted degree in $W[S]$
is $O(T^{-1/4})$.
For a sample $J_q$ of $W$ at scale $q\in\{t,T\}$, subtract the cut of
$S$ from the sum of its degrees and use~\eqref{eq:both}, also valid
with $q$ in place of $t$. We obtain
\begin{equation}\label{eq:small}
   2e(J_q[S])\le C q^{3/4}|S|,\qquad
   e_{J_q}(S,U\setminus S)\ge .9q|S| .
\end{equation}
Here $C$ is absolute. For the second bound use
$d_{J_q}(v)=(1+O(q^{-1/4})+O_N(\err))q$ on $U$ and subtract
$2e(J_q[S])$ from the degree sum over $S$.

If a cut of $J_t$ has fewer than $32t$ edges, then
\eqref{eq:both} bounds $e$ by an absolute constant. Its extension
from Lemma~\ref{lem:extend} has $\en(F)=O(1/p)<\mu d/10^5$ for large
$d$. By Lemma~\ref{lem:smooth} the smaller side in $U$ has size
$O(1/p)$, so~\eqref{eq:small} applies to that side and shows that
it has fewer than $64$ vertices. This completes \layerprop{a}.

\subsection{Avoiding the specified walks}

Fix one collection from \layerprop{e}. In each of its
layers $U$ of width $p$, sample $P[U]/p$ as in Lemma~\ref{lem:sample},
stopping at the penultimate scale $T=t^{32}$. Restrict the result
to $U$. This candidate graph $J_T$ has maximum degree at most $2T$
and satisfies~\eqref{eq:small}. Now specify the fixed edges and the
relations $\mathcal R_r$ as in \layerprop{e}. In the last round keep
every candidate edge independently
with probability $t/T$, using separate inputs for copies of an
edge in different layers. By Lemma~\ref{lem:select}, the last cut
tests use weight at most $t^{-640}=T^{-20}$ per input and satisfy
\eqref{eq:lll} with $\lambda=t^{-320}=T^{-10}$. Avoiding their bad
events ensures~\eqref{eq:both}, and thus a perfect matching in each
sampled graph by~\eqref{eq:hall}.

\localhead{Counting walks through an edge}
Fix $r$ in the range in (e) and a labelled candidate edge.
A forbidden walk uses $r$ distinct labelled candidate edges once each,
at most $2r$ fixed edges and no others, and its ends are related by
$\mathcal R_r$. We count those containing the given edge.
Append to such a walk a single jump from the last
vertex to the first, allowed by $\mathcal R_r$, so that we can start
the resulting closed walk at an end of the given edge. Keep the jump
marked even if its ends coincide.
For a fixed end of the given edge, all vertices reached by these
closed walks in either direction lie in a set of size at most
\[
                     2^r(4T+11)^{3r+2}<\exp(g/2).
\]
Indeed, there are at most $4T$ choices of a candidate edge and ten
of a fixed edge at each step. Allow one further symbol for the jump,
which has at most $2^r$ destinations, and sum over lengths up to
$3r+1$. The inequality holds for large $g$ since $r\le\sqrt g$
and $T$ is fixed.

On this common set orient each candidate graph by successively
deleting a vertex of minimum degree and directing its edges towards
later vertices. By~\eqref{eq:small}, applied also to every remaining
subset of the layer, the total outdegree at a vertex is $O(T^{3/4})$.
In one of the two directions of reading a closed walk at least $r/2$
candidate edges are traversed forward. Read it that way from the fixed
end, with the given edge first or last. Record the type of each step
(forward, backward, fixed or a jump) and the edge or jump taken.
The respective numbers of choices are $O(T^{3/4})$, $O(T)$, at most
ten and at most $2^r$. Including the step types gives at most
$C^r T^{7r/8}$ records for an absolute $C$. The marked jump determines
where to recover the original walk, up to reversal, which is harmless
by symmetry.

\localhead{The last choice}
For each distinct set of labelled candidate edges of a forbidden
walk, forbid the survival of the entire set. Even if several walks
give the same set we take just one event. A set of size $r$ survives
with probability $(t/T)^r$. Give its event weight $(2t/T)^r$.
Each set containing a given labelled candidate edge has at least
one of the records counted above. Hence the additional weight at
each input is at most
\[
           \sum_{r\ge10^5-1}(2Ct T^{-1/8})^r<T^{-20}
\]
for large $t$. The two kinds of events together use less than $T^{-10}$
per input. Since $(1-T^{-10})^r\ge2^{-r}$, condition~\eqref{eq:lll}
holds for both kinds at once. Choose a perfect matching in each
surviving graph. A forbidden walk in these matchings would have
all its candidate edges present, contrary to our choice. This proves
\layerprop{e} and completes the proof of the partition lemma.
Section~\ref{sec:finish} now gives Theorem~\ref{thm:main}, from
which we deduced Theorems~\ref{thm:ends} and~\ref{thm:matching}
in Section~\ref{sec:common}.\qed

\Needspace{10\baselineskip}
\section{Concluding remarks}\label{sec:last}

\localhead{Cayley graphs and cubes}
The \emph{Cayley graph} of a finite group $\Gamma$ with respect to an
inverse-closed set $D\subseteq\Gamma\setminus\{1\}$ has vertex set
$\Gamma$, with $x$ adjacent to $y$ if and only if $x^{-1}y\in D$.
Left multiplication acts transitively on the vertices. The graphs
in the theorem of Chen and Quimpo~\cite{CQ} are precisely the
connected Cayley graphs of degree at least three on abelian groups.
Indeed, let $\Gamma$ be a transitive abelian group of automorphisms
of $G$ and fix $v\in V(G)$. If $g\in\Gamma$ fixes $v$, then
$g(h(v))=h(g(v))=h(v)$ for every $h\in\Gamma$, so $g$ fixes every
vertex. Thus $g\mapsto g(v)$ is a bijection from $\Gamma$ to $V(G)$.
It identifies $G$ with the Cayley graph of $\Gamma$ with respect to
$D=\{g\in\Gamma: g(v)\text{ is adjacent to }v\}$.

For arbitrary groups, Bedert et al.~\cite{BDMP}
proved that a connected Cayley graph on $n$ vertices has a Hamilton
cycle if its degree is at least $n^{1-c}$, where $c>0$ is an absolute
constant and $n$ is sufficiently large.

For $d\ge2$, the $d$-dimensional cube has as vertices the binary
strings of length $d$, two being adjacent if they differ in exactly
one position. Dvo\v r\'ak~\cite{Dvorak} proved that every linear forest
in the cube with at most $2d-3$ edges extends to a Hamilton cycle.
Fink~\cite{Fink} proved the same for every perfect matching.
For large $d$, Theorem~\ref{thm:matching} allows us to specify which
edges to include and which to avoid in any matching of size at most
$cd$, where $c$ is the constant in that theorem.

\localhead{Hamilton paths after deleting vertices}
How much of Theorem~\ref{thm:ends} survives when we delete vertices?
Let $G,d,\gamma$ be as in Theorem~\ref{thm:main}, with $\gamma<1/4$,
and let $X\subseteq V(G)$ with $|X|+2\le\gamma d$. Though $G-X$
may have lost its vertex-transitivity, we can still determine exactly
which pairs of distinct vertices $u,v$ of $G-X$ are the ends of a
Hamilton path.

Take $S=\{u,v\}$ and let $P$ consist of the edge $uv$. A Hamilton
path from $u$ to $v$ in $G-X$ is equivalent to a Hamilton cycle
through $uv$ in $(G-X)+P$. Thus if $G$ is nonbipartite, every
pair works. If $G$ is bipartite with parts $V^+,V^-$, the necessary
and sufficient condition~\eqref{eq:balance} becomes
\[
 2\big(|V^+\setminus X|-|V^-\setminus X|\big)
                 =|S\cap V^+|-|S\cap V^-|.
\]
For equal remaining part sizes the ends must be in different parts.
If the sizes differ by one, both ends must be in the larger part.
A greater difference precludes a Hamilton path.

In particular, suppose $G$ is bipartite and $\gamma d\ge3$.
Before any deletion no two vertices of $V^+$ are the ends of a
Hamilton path. After deleting any one vertex of $V^-$, we can join
any two distinct vertices of $V^+$ by a Hamilton path.

\Needspace{7\baselineskip}
\medskip
\localhead{Declaration of AI use}
Under the authors' direction, ChatGPT (GPT-6.3 Astra) developed the proof,
formalized it in Lean~4, and wrote and proofread the manuscript.
The authors have not checked every detail of the proof.
On the basis of ChatGPT's explanations and the formal verification,
they believe the results are correct.

\end{document}